\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,tabularx,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{url}
\usepackage{graphicx}
\hypersetup{hidelinks,pdftitle={The exchange gradient coefficient of the electron gas between 7/81 and 10/81},pdfauthor={Alexander Ross Cohen}}
\AtBeginDocument{\hypersetup{hidelinks}}
\colorlet{blue}{black}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareUrlCommand\lean{\urlstyle{tt}}
\DeclareUrlCommand\post{\urlstyle{tt}}

\newcommand{\Kc}{K}
\newcommand{\Iloc}{I_{\mathrm{loc}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\notyet}[1]{not yet checked\textsuperscript{#1}}

\begin{document}

\title[The exchange gradient coefficient between $7/81$ and $10/81$]{The exchange gradient coefficient of the electron gas between $7/81$ and $10/81$: exact limit points and crossover functions in wave number and screening, with Lean proofs}

\author*[1]{\fnm{Alexander Ross} \sur{Cohen}}\email{alexander.ross.cohen@gmail.com}

\affil*[1]{\orgname{Other Mindset Lab LLC}, \orgaddress{\city{Washington}, \state{DC}, \country{USA}}. ORCID: \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}}

\makeatletter\gdef\@presentaddresstext{\vskip-16pt Preprint, 31 December 2026. \href{https://doi.org/10.5281/zenodo.25838783}{doi:10.5281/zenodo.25838783} (Zenodo). Not peer reviewed. Licence: CC BY 4.0.}\global\presentaddresstrue\makeatother

\abstract{For an electron gas whose density varies slowly and weakly, the exchange energy is the local term plus a gradient correction with a coefficient $\mu$ in the enhancement factor $1+\mu s^2$. Two values are in the literature: Sham's $7/81$, from a screened interaction whose screening is removed after the wave number $k$ goes to zero, and $10/81$, from the bare Coulomb interaction. That the order of the two limits is the cause is known. We define the coefficient by linear response, from the lowest determinants of a periodic box in a cosine potential, as a function $\nu(k,m)$ of $k$ and the screening wave number $m$, and determine its behaviour near the origin with proofs checked in Lean~4. For Yukawa screening its limit points are exactly the interval $[7/81,10/81]$, and $\nu(cm,m)$ tends as $m\to0$ to an explicit function of $c$ that takes every value strictly between the ends. For continuous regulators $g(q^2/m^2)$ in a stated class there is such a limit function for each $g$; its limits for $k/m\to\infty$ and $k/m\to0$ are $10/81$ and $(7+3g(0))/81$. With the bare interaction from the start the infinite-volume coefficient exists and tends to $10/81$ as $k\to0$. For one cut-off the formula agrees to within $0.0005$ in $81\mu$ with $16$ of the $18$ points compared of a numerical curve published by Liao on 30 December 2026; the largest difference is $0.0063$.
The exchange formulas of a 2026 e-print with a density-dependent screening, which concludes that the coefficient depends on the regulator, imply, as we transcribe them, a limit that does not depend on how the screening follows the density, when both parts of one of its relations are kept.
The proofs were produced by AI systems; models from another vendor compared most of the Lean statements with their informal claims, and no human specialist has reviewed the work.}



\enlargethispage{10\baselineskip}
\maketitle
\thispagestyle{empty}

\section{Introduction}\label{sec:intro}

\subsection{Two values for one coefficient}

Let $n(\mathbf r)$ be the density of an electron gas that is not spin polarised. In the local density approximation the exchange energy is $\int e_x(n)\,d\mathbf r$, where $e_x(n)=-\frac{3}{4\pi}(3\pi^2n)^{1/3}n$ is the exchange energy per volume of a uniform gas, in atomic units. For a density that varies slowly one expects a correction of second order in the gradient,
\begin{equation}\label{eq:gea}
E_x[n]\approx\int e_x(n)\,\bigl(1+\mu s^2\bigr)\,d\mathbf r,\qquad s=\frac{|\nabla n|}{2(3\pi^2 n)^{1/3}\,n}.
\end{equation}
The number $\mu$ is the \emph{exchange gradient coefficient}. It is used in the construction of density functionals; PBEsol, for example, takes $\mu=10/81$~\cite{PBEsol}.

Two values are in the literature, and they have been argued about for decades. Sham~\cite{Sham71} is reported to have obtained $\mu=7/81$ by replacing the Coulomb interaction $4\pi/q^2$ by a screened one, $4\pi/(q^2+m^2)$, letting the wave vector of the density modulation go to zero, and removing the screening $m$ at the end~\cite{Qian15,EV90,Tou23}. The value $10/81$, which is $10/7$ times Sham's, is obtained with the bare interaction: Engel and Vosko~\cite{EV90} give a closed form of the static response function that contains it. A coefficient of that size was first obtained by Geldart and Taylor~\cite{GT70} in 1970, before Sham's, as Perdew et al.~\cite{Per26} (p.~3) report. That the difference comes from the order of two limits is also known. By its abstract, the paper of Kleinman and Lee~\cite{KL88} finds Sham's value when the wave vector goes to zero before the screening, and $1.42$ times that value when the screening goes to zero first; Perdew et al.~\cite{Per26} (p.~3) report the argument, and Toulouse's review~\cite{Tou23} (p.~29) states both values with the remark on the order of limits.

The question was reopened in 2026. In version~1 of their e-print, Benites, Rosado and Manousakis~\cite{Ben26} conclude that the exchange coefficient by itself depends on how the interaction is regularised and has no definite value. Perdew et al.~\cite{Per26} argue for the existence of the expansion with $10/7$ of Sham's coefficient. A Comment~\cite{Com26} by the authors of~\cite{Ben26} questions how singular integrals are treated in calculations with the bare interaction, which in its account need a principal value or another prescription, and asks why the unscreened value should be preferred even if those calculations are accepted, since Sham's value is found for any screening however weak. It stresses that the ambiguity cancels in the sum of exchange and correlation. On 30 December 2026 Liao~\cite{Liao26} published a preprint in which the second-order exchange energy of a slowly varying system is a local term plus an integral over classical orbits. Its main conclusion concerns modulations of finite strength: for the Coulomb interaction the second-order term is then nonlocal, with an effective coefficient that differs between the systems computed there by almost a factor of two, and it takes the form of a gradient term, with $10/81$, in linear response only. The preprint also states that which of the two values applies is decided by the range of the interaction relative to the length of the modulation, and it shows a numerical curve that runs from one value to the other.

This paper treats the question as one of analysis. We fix a definition of the coefficient that starts from ground-state determinants in a finite periodic box, with a wave number $k$ and a screening wave number $m$ that are both positive, and we prove what this function of two variables does near the origin.

\subsection{Results}

Units are $\hbar=m_e=e^2=k_F=1$ throughout, where $k_F$ is the Fermi wave number of the unperturbed gas. The coefficient of the box determinants, defined in Section~\ref{sec:setting}, is called $\nu(k,m)$.

\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \textbf{The definition gives the usual response integral} (Section~\ref{sec:ident}). For $0<k\le1/2$ and $m>0$ the coefficient of $\eps^2$ in the exchange energy of the lowest determinants in the potential $2\eps\cos(kz)$ has a unique infinite-volume limit. It is the static limit of the first-order exchange integral, Eq.~(4) of Qian~\cite{Qian15}, with the screened interaction in place of the Coulomb one (Theorem~\ref{thm:ident}). To first order in the interaction it is the exchange part of the ground energy of the interacting electrons in the box, with all plane waves (Theorem~\ref{thm:first}).
\item \textbf{The limit points are exactly $[7/81,10/81]$} (Theorem~\ref{thm:nu}). Along $k=cm$, as $m\to0$, $\nu$ tends to
\begin{equation}\label{eq:nuray}
\nu_\ast(c)=\frac{10}{81}-\frac{4}{27}\int_0^1\frac{(1-t)^3}{1+c^2t^2}\,dt ,
\end{equation}
with two-sided bounds for every $c>0$ (Theorem~\ref{thm:ray}, Proposition~\ref{prop:speed}).
\item \textbf{Both iterated limits exist} (Theorem~\ref{thm:iter}): $10/81$ when $m\to0$ first and $7/81$ when $k\to0$ first. At fixed $m$ the value of $\nu$ as $k\to0$ has a closed form, which may be known from work that we could not read (Section~\ref{sec:lit}). The convergence is not uniform near $m=0$: along each ray $k=cm$ with $0<c\le1$ the difference from it lies between $c^2/600$ and $c^2/400$ for all sufficiently small $m$ (Theorem~\ref{thm:wave}).
\item \textbf{Without a regulator the limit is $10/81$} (Section~\ref{sec:bare}). With the bare interaction in the box from the start, the infinite-volume coefficients exist, and the gradient coefficient tends to $10/81$ as $k\to0$ (Theorem~\ref{thm:bare}). No limit in the screening is taken, so the question of its order does not arise.
\item \textbf{Frequency} (Section~\ref{sec:freq}). The static limit may be taken from anywhere in the upper half of the complex frequency plane (Theorem~\ref{thm:freq}).
\item \textbf{Regulators} (Section~\ref{sec:reg}). For interactions $4\pi g(q^2/m^2)/q^2$ with $g$ in an explicit class, the response integral has an explicit crossover function and an explicit set of limit points (Theorems~\ref{thm:regray} and~\ref{thm:regint}). If $g$ is also continuous, these are the crossover function and the limit points of the gradient coefficient of the box determinants (Theorem~\ref{thm:regdet}). For every cut-off of $1/r$ by a decreasing profile in a stated class, the limit points for the box determinants fill the same interval as for Yukawa screening (Corollary~\ref{cor:cut}).
\item \textbf{Applications} (Section~\ref{sec:app}). A closed formula reproduces the numerical curve of~\cite{Liao26}.
A second application is an account of the regulator dependence reported in~\cite{Ben26}, based on the formulas of its e-print.
\end{enumerate}

\subsection{What is and is not claimed}\label{sec:claims}

The two values $7/81$ and $10/81$, the fact that they belong to two orders of limits, the closed form of the bare response and the dependence on the ratio of range to wavelength are known, and Section~\ref{sec:lit} says from where. A remark on what is left is in order. If a function of $k,m>0$ is continuous, two different iterated limits already force every value between them to be a limit point, because the function takes all intermediate values on small arcs around the origin. So the statement that the interval is contained in the set of limit points could be had from the two known limits and continuity. What the theorems here add to this is that there are no others, the function~\eqref{eq:nuray} of $k/m$, the start from determinants in a box, and the treatment of a class of regulators, with complete proofs. For the case without a regulator, proofs of the closed form of the bare response are already claimed by Glasser~\cite{Gla95}, by the abstract, and given by Qian~\cite{Qian15}; what the theorems add there is the infinite-volume statement that starts from the determinants. We have not found these additions in the literature searched. Section~\ref{sec:lit} describes the search, including what was not searched and which sources we could not read.

The coefficient studied here belongs to linear response: the strength $\eps$ of the potential goes to zero before $k$ does. For slow modulations of fixed strength Liao~\cite{Liao26} finds that no constant coefficient describes the second-order term of the Coulomb interaction. Nothing in this paper bears on that case.

We do not claim to decide which order of limits a density functional ought to use. For the exchange energy of electrons with the Coulomb interaction there is no screening in the definition, which is the argument of Kleinman and Lee~\cite{KL88}, by the abstract, for removing the screening first, and Theorem~\ref{thm:bare} says what the coefficient defined here is in that case. The value $7/81$ is what the same definition gives when the range of the interaction is long compared with $1/k_F$ and the modulation is long compared with that range. At a fixed range the value for slow modulations is a different number, given in closed form in Theorem~\ref{thm:wave}; this value may be known already (Section~\ref{sec:lit}). In units of the bare local energy, $81\,\nu(0+,m)$ is $6.76$ at $m=0.1$ and $4.57$ at $m=0.5$; in units of the screened one it would be $8.19$ and $10.48$ (numerical, on paper; Section~\ref{sec:match}).

Nothing here concerns exchange and correlation together. For their sum, Toulouse~\cite{Tou23} (p.~29) combines Sham's value with the correlation coefficient of Ma and Brueckner, on the belief, which he reports, that both contain a similar problem of the order of limits; and Perdew et al.~\cite{Per26} (p.~10) report that Perdew and Kurth accepted $10/7$ of Sham's coefficient for exchange and agreed that the coefficient of Geldart and Rasolt, whose exchange part is Sham's, is right for exchange and correlation together.

A theorem marked ``Lean'' below has been proved in the proof assistant Lean~4: a program has checked every step from the definitions in the file and the axioms of mathematics. This excludes a gap in the proof, as far as the checking program is correct. It does not show that the definitions are the right ones, so Section~\ref{sec:setting} writes them out in ordinary notation, and Section~\ref{sec:methods} says who has compared what with what. What is on paper only is marked where it occurs. The proofs are the Lean files. This text gives the idea of the main ones and no complete proof in ordinary mathematical prose.

\section{Setting}\label{sec:setting}

\subsection{The box and its lowest determinants}\label{sec:box}

Take a periodic cube of side $L$. Its plane waves are labelled by $a\in\mathbb Z^3$ and have momentum $p_a=2\pi a/L$. Fix an integer $M\ge1$, put $\mathbf M=(0,0,M)$, and let $k=2\pi M/L$ be the wave number of the potential $2\eps\cos(kz)$, with $\eps$ real. The number of electrons with each spin is
\[ N(L)=\#\{a\in\mathbb Z^3: |p_a|<1\}, \]
so that $k_F=1$ and the mean density tends to $n_0=1/(3\pi^2)$ as $L\to\infty$.

A family of \emph{orbitals} $\varphi=(\varphi_1,\dots,\varphi_N)$ is given by coefficients $\varphi_i(a)$, $a\in\mathbb Z^3$, with $\sum_a|\varphi_i(a)|^2<\infty$, finite kinetic energy $\sum_a\frac12|p_a|^2|\varphi_i(a)|^2<\infty$, and $\sum_a\overline{\varphi_i(a)}\varphi_j(a)=\delta_{ij}$. Its one-body energy, for one spin, is
\begin{equation}\label{eq:onebody}
\mathcal E_\eps(\varphi)=\sum_{i}\sum_a\Bigl(\tfrac12|p_a|^2|\varphi_i(a)|^2+2\eps\,\mathrm{Re}\,\overline{\varphi_i(a)}\,\varphi_i(a+\mathbf M)\Bigr),
\end{equation}
the expectation of $-\frac12\Delta+2\eps\cos(kz)$. The family is \emph{lowest} at $\eps$ if it has $N(L)$ members and no family of $N(L)$ orbitals has smaller $\mathcal E_\eps$. Lowest families exist for every $\eps$ (\lean{R13.E13B.Reader.ground_exists}). A lowest determinant is the Kohn--Sham determinant of its own density, with $2\eps\cos(kz)$ as its Kohn--Sham potential, so that $E_x$ below is the exact exchange energy of density functional theory at that density, with the interaction $v$ named next. The one-body density matrix for one spin is $\gamma_{ab}=\sum_i\varphi_i(a)\overline{\varphi_i(b)}$.

Let $v$ be the Fourier transform of the interaction. We use the \emph{Yukawa} or screened interaction and the \emph{bare} Coulomb interaction,
\[ v_m(q)=\frac{4\pi}{|q|^2+m^2}\quad(m>0),\qquad v_{0}(q)=\frac{4\pi}{|q|^2}\quad(q\ne0),\quad v_0(0)=c_0, \]
where $c_0$ is an arbitrary real number that will turn out not to matter ($c_0=0$ is the neutralising background). The exchange energy per volume of the determinant in which each orbital is filled with both spins is
\begin{equation}\label{eq:ex}
E_x(\gamma)=-\frac1{L^6}\,\mathrm{Re}\sum_{a,b,c\in\mathbb Z^3}v(p_a-p_c)\,\gamma_{ab}\,\overline{\gamma_{c,\,b-a+c}} .
\end{equation}
The coefficient of $e^{-ikz}$ in the density of both spins is
\begin{equation}\label{eq:rho}
\rho(\gamma)=\frac{2}{L^3}\sum_a\gamma_{a,\,a+\mathbf M}.
\end{equation}
When $\rho(\gamma)$ is real, the density contains the term $2\rho\cos(kz)$. For the lowest determinants at small $|\eps|$ it is real (on paper), because the one-body Hamiltonian is real in this basis and its lowest projection is unique.

\begin{definition}[Response coefficients]\label{def:resp}
Real numbers $E,D$ are the \emph{coefficients of the box} $(L,M)$ for the interaction $v$ if, for every choice of a lowest family $\varphi_\eps$ at each real $\eps$, with density matrices $\gamma_\eps$,
\[ \frac{E_x(\gamma_\eps)-E_x(\gamma_0)}{\eps^2}\to E,\qquad \frac{\rho(\gamma_\eps)}{\eps}\to D\qquad(\eps\to0). \]
The second limit is taken in $\mathbb C$.
Real numbers $X_1,X_0$ are the \emph{infinite-volume responses} at wave number $k$ if for every $j=1,2,\dots$ the box of side $L=2\pi j/k$, with $M=j$, has coefficients $E_j,D_j$, and $E_j\to X_1$, $D_j\to X_0$ as $j\to\infty$.
\end{definition}

The sides $2\pi j/k$ are the multiples of the wavelength, so that the potential fits the box. The order of the limits is part of the definition: first $\eps\to0$, then $L\to\infty$, both at fixed $k$ and fixed interaction. Limits in $k$ and $m$ come last. The number of electrons is chosen anew for each box as the closed shell $|p_a|<1$, so that at $\eps=0$ the lowest determinant is unique; other electron numbers are not treated. Most theorems below assume $k\le\frac12$. This bound is a hypothesis of the Lean files. It does not restrict the limits studied here, which concern small $k$ only. Theorem~\ref{thm:freq}(a) and~(b) and the first statement of Proposition~\ref{thm:static} hold for $k<2$; how far the others extend was not examined.

There is a second version of the definition, in which the orbitals are restricted to a finite set $B$ of plane waves. In that version a determinant is given by its density matrix, a Hermitian projection $\gamma$ on $\mathbb C^B$ of trace $N$, and it is lowest if it minimises the trace of the one-body Hamiltonian against $\gamma$. Call $B$ \emph{large enough} for the box $(L,M)$ if it contains every $a$ with $|p_a|<1$ and also $a+\mathbf M$ and $a-\mathbf M$ for each such $a$. Theorem~\ref{thm:ident}(b) says that every large enough $B$ gives the same coefficients as the set of all plane waves.

\subsection{The response integral}

Let $n_p=1$ for $|p|<1$ and $n_p=0$ otherwise, $e_p=|p|^2/2$, and let $\mathbf k$ be the vector of length $k$ along the third axis. For complex $w$ with $\mathrm{Im}\,w>0$ put
\begin{multline}\label{eq:eq4}
\Pi_1(k,m;w)=2\int\!\frac{d^3p}{(2\pi)^3}\int\!\frac{d^3p'}{(2\pi)^3}\;\frac{4\pi}{|p-p'|^2+m^2}\;
\frac{(n_p-n_{p+\mathbf k})(n_{p'}-n_{p'+\mathbf k})}{w+e_p-e_{p+\mathbf k}}\\
\times\left[\frac1{w+e_p-e_{p+\mathbf k}}-\frac1{w+e_{p'}-e_{p'+\mathbf k}}\right].
\end{multline}
This is our transcription of Eq.~(4) of~\cite{Qian15} (version~2 of the e-print), with two changes: the real frequency with an infinitesimal positive imaginary part has become a complex number $w$ in the upper half plane, and the Coulomb factor $4\pi/|p-p'|^2$ has become the screened one. For $m=0$ it is the integral with the bare interaction. The source calls the function of Eq.~(4) the lowest-order correction to the proper linear response and takes its derivation from diagrammatic perturbation theory. The term with the square of the first denominator comes from the self-energy diagrams, and the other from the vertex diagram. For $m>0$ and $\mathrm{Im}\,w>0$ the integrand is absolutely integrable (\lean{R11.E11.Final.Ig_integrable}).

The response of the noninteracting gas is Lindhard's function. For $0<k<2$ we write
\begin{equation}\label{eq:lind}
f(k)=\frac12+\frac{1-k^2/4}{2k}\,\ln\frac{2+k}{2-k},\qquad f(k)=1-\frac{k^2}{12}+O(k^4)\quad(k\to0).
\end{equation}

\subsection{From the response to the gradient coefficient}\label{sec:match}

By Definition~\ref{def:resp} the density amplitude is $a=2X_0\eps$ to first order and the exchange energy per volume changes by $X_1\eps^2$ to second order. In terms of $a$ the change is $\frac14\kappa\,a^2$ with the \emph{exchange kernel}
\begin{equation}\label{eq:kernel}
\kappa(k,m)=\frac{X_1(k,m)}{X_0(k)^2}.
\end{equation}
The gradient functional has to be compared at the same density. The density of the determinants is $n_0+a\cos kz$ up to terms of order $a^2$ whose mean is zero, because the number of electrons is fixed. Such terms do not change the second-order energy of the functional: at a uniform density its first variation depends only on the mean of the change. So for real $\mu$, $k>0$ and small $a$ let
\[ \mathcal G_\mu(k,a)=\frac{k}{2\pi}\int_0^{2\pi/k}e_x(n)(1+\mu s^2)\,dz,\qquad n(z)=n_0+a\cos kz , \]
the value per volume of the functional in~\eqref{eq:gea}.

\begin{proposition}[Second-order energy of the gradient functional]\label{prop:grad}
For every real $\mu$ and every $k>0$,
\[ \lim_{a\to0}\frac{\mathcal G_\mu(k,a)-\mathcal G_\mu(k,0)}{a^2}=-\frac\pi4\Bigl(1+\frac98\,\mu k^2\Bigr). \]
\end{proposition}

\smallskip\noindent Lean: \lean{R12.E12C.Grad.gradient_second}. The term without $\mu$ is the local density approximation: $e_x''(n_0)=-\pi$, and the mean of $\cos^2kz$ is $1/2$. The factor $\frac98k^2$ comes from the mean of $s^2=\frac{(3\pi^2)^2}{4}a^2k^2\sin^2kz+O(a^3)$ multiplied by $e_x(n_0)$.

\begin{definition}[Gradient coefficient of the determinants]\label{def:nu}
Let $\kappa_0(m)=\lim_{k\to0+}\kappa(k,m)$ be the local part of the kernel, where this limit exists. For $0<k\le\frac12$ and $m>0$ the number $\nu(k,m)$ is the value of $\mu$ for which the gradient functional and the determinants have the same second-order energy beyond the local part:
\begin{equation}\label{eq:nudef}
-\frac\pi4\Bigl(1+\frac98\,\nu(k,m)\,k^2\Bigr)+\frac\pi4=\frac{\kappa(k,m)-\kappa_0(m)}4 .
\end{equation}
\end{definition}

So $-\frac{9\pi}8\,\nu k^2=\kappa-\kappa_0$. On paper, $\kappa_0(m)$ is the second derivative at $n_0$ of the exchange energy per volume of the uniform gas with the interaction $v_m$, so that~\eqref{eq:nudef} subtracts the local density approximation for the same interaction; for $\kappa_0(m)$ as given in Theorem~\ref{thm:nu}(a) this was checked numerically at $m=0.1$, $0.5$ and $1$. Two choices are built into this definition. The local energy density $e_x$ that sets the scale of $\nu$ is the one for the bare interaction, also when $m>0$. This matters at fixed $m$. Toulouse, Colonna and Savin~\cite{TCS04} divide instead by the exchange energy density of the uniform gas with the screened interaction. For Yukawa screening the ratio of the screened to the bare local energy is, on paper,
\[ R(m)=\frac43\int_0^2\Bigl(1-\frac{3q}4+\frac{q^3}{16}\Bigr)\frac{q^2}{q^2+m^2}\,dq , \]
which tends to $1$ as $m\to0$ and is $0.826$ at $m=0.1$ and $0.436$ at $m=0.5$ (numerical, on paper). In their convention the coefficient is ours divided by $R(m)$. The second choice is that $m$ is a fixed number: it does not follow the density. A screening tied to the local density is not covered by the definition.
Section~\ref{sec:benites} comes back to this point.

A \emph{limit point} of a function $h(k,m)$ at the origin is a number $x$ such that for all $\epsilon',\delta>0$ there are $k,m$ with $0<k<\delta$, $0<m<\delta$ and $|h(k,m)-x|<\epsilon'$. A function with two different limit points has no limit at the origin.

\section{The determinants give the response integral}\label{sec:ident}

\begin{theorem}[Exchange response of the box]\label{thm:ident}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Let $0<k\le\frac12$ and $m>0$. For the interaction $v_m$ the infinite-volume responses of Definition~\ref{def:resp} exist and are unique. They are
\[ X_1(k,m)=\lim_{\eta\to0+}\Pi_1(k,m;i\eta),\qquad X_0(k)=-\frac{f(k)}{\pi^2}. \]
\item Let $L>0$, $m>0$, $M\ge1$, and let $B$ be a finite set of plane waves that is large enough for the box $(L,M)$. Then $E,D$ are the coefficients of the box with all plane waves if and only if they are its coefficients with the plane waves in $B$. For $k,m>0$ the infinite-volume responses with all plane waves are those obtained with every sequence of large enough finite sets.
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: (a) \lean{R13.E13B.Reader.response_is_eq4} for all plane waves, \lean{R12.E12C.Reader.response_is_eq4} for finite sets; (b) \lean{R13.E13B.Reader.expands_iff}, \lean{response_iff}. Since the sum in~\eqref{eq:ex} runs over infinitely many labels, its convergence has to be known. For $v_m$ it converges absolutely for every family of orbitals with finite kinetic energy (\lean{R14.E14A.Reader.sums_converge}), at $\eps=0$ as well as at $\eps\ne0$.

\medskip\noindent\emph{Idea of the proof.} At $\eps=0$ the filled levels have energy below $1/2$ and the empty ones at least $1/2$. In a finite box there is a gap, and for small $\eps$ the lowest determinant is unique. The projection $\gamma_\eps$ then has an expansion $\gamma_0+\eps\gamma_1+\eps^2\gamma_2+\cdots$ that is found order by order from the facts that it commutes with the one-body Hamiltonian and that $\gamma_\eps^2=\gamma_\eps$. The term $\gamma_1$ links only $p$ and $p\pm\mathbf k$, with entries $(n_p-n_{p+\mathbf k})/(e_p-e_{p+\mathbf k})$. Everything that enters the coefficient of $\eps^2$ lives on the Fermi sphere and its two translates, which is why any large enough finite set gives the same value. Collecting terms, with $f_p=n_p-n_{p+\mathbf k}$ and $D_p=e_p-e_{p+\mathbf k}$,
\begin{equation}\label{eq:boxsum}
E=\frac{2}{L^6}\sum_{p,p'}v_m(p-p')\,\frac{f_pf_{p'}}{D_p}\Bigl(\frac1{D_p}-\frac1{D_{p'}}\Bigr),
\end{equation}
which is the integrand of~\eqref{eq:eq4} at $w=0$ with sums for integrals. (Symmetrised in $p$ and $p'$ it contains the square of $1/D_p-1/D_{p'}$, a form that Kukkonen~\cite{Kuk26} derives from the diagrams for any static interaction; for the bare interaction it is, as he reports, in Geldart and Taylor~\cite{GT70}.) A term with $f_p=0$ is read as zero, and $f_p\neq0$ forces $D_p\ne0$, so no denominator vanishes in the box. As $L\to\infty$ the terms with small $D_p$ become large. They are controlled by a reflection: with $q=p+\frac12\mathbf k$, changing the sign of the third component of $q$ changes the sign of $D_p$ and of $f_p$, so that the sum over $p'$ of $f_{p'}v_m(p-p')$ vanishes linearly where $D_p$ does. After this has been used there is an integrable majorant that does not depend on $L$, and dominated convergence gives an iterated integral whose outer integral converges absolutely. No principal value and no prescription for the singularity is put in by hand: the symmetry of the set of plane waves does what a symmetric exclusion of the singularity would do. Letting $\eta\to0+$ in $\Pi_1(k,m;i\eta)$ gives the same iterated integral.

\medskip
The next two theorems say that~\eqref{eq:ex} is the exchange energy in the usual sense.

\begin{theorem}[Interaction energy of the determinant]\label{thm:slater}
Let $L,m>0$, let $\varphi$ be any family of $N$ orbitals in the sense of Section~\ref{sec:box}, and let $\Psi$ be the normalised Slater determinant of $2N$ electrons in which each orbital is filled with both spins. Let $W$ be the pair interaction $\sum_{i<j}u(\mathbf r_i-\mathbf r_j)$, where $u$ is the periodic $L^2$ function with the Fourier series $L^{-3}\sum_qv_m(p_q)e^{ip_q\cdot\mathbf r}$, convergent in $L^2$. Then
\[ \frac{\langle\Psi,W\Psi\rangle}{L^3}=\frac12\sum_{q}v_m(p_q)\,|n_q|^2+E_x(\gamma),\qquad n_q=\frac2{L^3}\sum_a\gamma_{a+q,\,a}, \]
where $n_q$ are the Fourier coefficients of the density of $\Psi$. The direct and exchange sums, and the momentum-space sums that define $W\Psi$ and its expectation, converge absolutely. Consequently Theorem~\ref{thm:ident}(a) holds with $E_x$ defined as the expectation of the pair interaction per volume minus the direct energy $\frac12\sum_qv_m(p_q)|n_q|^2$.
\end{theorem}

\smallskip\noindent Lean: \lean{R14.E14A.Reader.interaction_energy}, \lean{same_definitions}, \lean{density_is_expectation}, \lean{sums_converge}, \lean{response_is_eq4}. This is the Slater--Condon rule, a textbook fact; what matters here is that it is stated for the same objects as the other theorems. The direct sum includes $q=0$. In Lean, $\Psi$ is a function of the plane-wave label and spin of each electron, and $W$ acts by shifting two labels by opposite amounts. That these labels are the Fourier coefficients of functions of position is used on paper: Parseval's theorem identifies the states, and finite kinetic energy is membership in $H^1$. For the interaction, also on paper, the finite Fourier sums of $u$ converge to $u$ in $L^2$ and so in $L^{3/2}$ of the box, and by H\"older's and Sobolev's inequalities the quadratic forms converge on states of finite kinetic energy. The same argument covers the bare interaction and the interactions of Section~\ref{sec:reg} with bounded $g$, because $4\pi/|q|^2$ times a bounded function is square summable over the nonzero momenta of the box. The sum over $q$ of the expectation converges absolutely (for $v_m$ this is \lean{sums_converge}, and the others are bounded by a multiple of it for $q\ne0$), so both ways of forming the expectation give the same number.

The last theorem of this section is about the interacting electrons. A \emph{state} is an antisymmetric function of the plane-wave labels and spins of $2N(L)$ electrons that has norm $1$ and finite kinetic energy. All plane waves of the box are allowed. For a state $\Psi'$ let $\mathcal Q_{\eps,\tau}(\Psi')$ be the expectation of
\begin{equation}\label{eq:manybody}
\sum_i\bigl(-\tfrac12\Delta_i+2\eps\cos(kz_i)\bigr)+\tau W ,
\end{equation}
where $W$ is the pair interaction with the Fourier coefficients $v$, and let the \emph{ground energy} $\mathcal E(\eps,\tau)$ be the infimum of $\mathcal Q_{\eps,\tau}$ over all states. The interaction $v$ is $v_m$ with $m>0$, or the bare interaction $v_0$ with a value $c_0\ge0$ at $q=0$.

\begin{theorem}[First order in the interaction]\label{thm:first}
Let $L>0$ and $M\ge1$, and let $v$ be one of these interactions.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item There is $\eps_0>0$ such that for $|\eps|<\eps_0$ and any lowest orbitals the determinant $\Psi$ is a state and minimises $\mathcal Q_{\eps,0}$ over all states. The states with the same energy at $\tau=0$ are exactly the phase factors times $\Psi$.
\item There is $\eps_0>0$ such that for $|\eps|<\eps_0$ and any lowest orbitals the following holds. For small $|\tau|$ the energies $\mathcal Q_{\eps,\tau}$ are bounded below on the states. The function $\tau\mapsto\mathcal E(\eps,\tau)$ is differentiable at $0$, and its derivative there is $\langle\Psi,W\Psi\rangle$, that is, $L^3$ times the sum of the direct energy and $E_x(\gamma)$.
\item Let $0<k\le\frac12$. In the box of side $2\pi j/k$, with $M=j$, let $E^{(1)}_j(\eps)$ be $\partial_\tau\mathcal E(\eps,0)/L^3$ minus the direct energy of the lowest orbitals at $\eps$. Then $(E^{(1)}_j(\eps)-E^{(1)}_j(0))/\eps^2$ has a limit $e_j$ as $\eps\to0$, and as $j\to\infty$
\[ e_j\to\lim_{\eta\to0+}\Pi_1(k,m;i\eta)\ \text{ for } v_m,\qquad e_j\to\lim_{w\to0,\ \mathrm{Im}\,w>0}\Pi_1(k,0;w)\ \text{ for } v_0 . \]
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: \lean{R17.Z17D.Reader.noninteracting_ground}, \lean{interaction_derivative}, \lean{first_order_is_eq4}, \lean{first_order_is_eq4_bare}. The limit for $v_0$ is $I(k)/\pi^3$ with the closed form $I(k)$ of Section~\ref{sec:bare}. The idea of (b) is that the interaction is bounded by the kinetic energy plus the norm. A state whose energy at $\tau=0$ is close to the lowest one is then close to a phase times $\Psi$, because of the gap, and its interaction energy is close to $\langle\Psi,W\Psi\rangle$.

Theorem~\ref{thm:first} is about the first derivative in $\tau$ at fixed $L$. We do not show that the infimum is attained when $\tau\neq0$. We do not claim that the expansion in $\tau$ converges for the infinite gas, or that the limits $\tau\to0$ and $L\to\infty$ may be exchanged. Inside a finite set of plane waves that is large enough, the same three statements hold for $v_m$, and there the ground energy is attained at every $\tau$ (\lean{R15.X15C.Reader}).

\section{The coefficient as a function of wave number and screening}\label{sec:two}

\subsection{Reduction to one dimension}

The six-dimensional integral~\eqref{eq:eq4} is linear in the interaction, so in the static limit it can be written as an integral of the interaction against a density in the squared momentum transfer $y=|p-p'|^2$. The point of this subsection is that the density is explicit. For $0<k\le\frac12$ and $s,Q\ge0$ let
\[ \ell(k)=\ln\frac{2+k}{2-k},\qquad G(s,Q)=\tfrac14\max\bigl\{0,\ \min(1,(s+Q)^2)-(s-Q)^2\bigr\}, \]
\begin{align*}
T_A(k,Q)=\frac1{k^2}\Bigl[&k\,\ell(k)\,G(1,Q)+\int_{1-k}^{1+k}\frac{2k\,(G(s,Q)-G(1,Q))}{1-s^2}\,ds\\
&-\int_{1-k}^{1}\frac{G(s,Q)}{s+k/2}\,ds+\int_1^{1+k}\frac{G(s,Q)}{s-k/2}\,ds\Bigr],
\end{align*}
and, with $r_x=\sqrt{1-k^2/4+x^2}$ and $d=|x-x'|$,
\begin{align*}
T_B(k,Q)&=-\frac1{2k^2}\int_{-k/2}^{k/2}\!\int_{-k/2}^{k/2}\frac{\max\{0,\,h_+-h_-\}}{2d}\,dx\,dx',\\
h_+&=\min(r_x+d,\,r_{x'}+Q),\qquad h_-=\max(r_x-d,\,|r_{x'}-Q|).
\end{align*}
The integrands may be given any value at $s=1$ and at $x=x'$. Put $T(k,y)=T_A(k,\sqrt y)+T_B(k,\sqrt y)$. Only $0\le y\le(2+k)^2$ enters below, since $2+k$ is the largest distance between two points of the union of the Fermi sphere and its translate by $-\mathbf k$.

\begin{theorem}[Density of the static exchange response]\label{thm:density}
Let $0<k\le\frac12$, $m>0$ and $\theta>0$. As $w\to0$ with $\mathrm{Im}\,w>0$ and $\mathrm{Im}\,w\ge\theta|w|$,
\[ \pi^3\,\Pi_1(k,m;w)\ \to\ I(k,m):=\int_0^{(2+k)^2}\frac{T(k,y)}{y+m^2}\,dy . \]
\end{theorem}

\smallskip\noindent Lean: \lean{R11.E11.Final.response_sector}, \lean{response_eq}. The condition on $w$ describes a sector about the imaginary axis; Theorem~\ref{thm:freq} removes it. With Theorem~\ref{thm:ident}, $I(k,m)=\pi^3X_1(k,m)$. The factor $\pi^3$ is the normalisation of Engel and Vosko and of Qian, in which the bare response tends to $-1$ at zero wave number.

\subsection{Limit points}

\begin{theorem}[The $k^2$ coefficient of the response]\label{thm:K}
Let
\[ \Iloc(m)=-1+\frac{m^2}4\ln\Bigl(1+\frac4{m^2}\Bigr),\qquad \Kc(k,m)=\frac{I(k,m)-\Iloc(m)}{k^2}. \]
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For $0<m<1$, $I(k,m)\to\Iloc(m)$ as $k\to0+$.
\item The set of limit points of $\Kc$ at the origin is exactly $[\frac1{36},\frac5{72}]$. In particular $\Kc$ has no limit as $(k,m)\to(0,0)$ with $k,m>0$.
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: \lean{R11.E11.Final.local_term}, \lean{limit_points}, \lean{no_limit}. Theorem~\ref{thm:fixedm} gives (a) for every $m>0$.

\begin{theorem}[The gradient coefficient]\label{thm:nu}
Let $X_1(k,m)$ and $X_0(k)$ be the infinite-volume responses for the screened interaction $v_m$, for $0<k\le\frac12$ and $m>0$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For $0<m<1$ the limit $\kappa_0(m)$ of the exchange kernel as $k\to0+$ exists; it is $\kappa_0(m)=\pi\,\Iloc(m)$. So $\nu(k,m)$ is defined by~\eqref{eq:nudef} near the origin.
\item $81\,\nu(k,m)-\bigl(12-72\,\Kc(k,m)\bigr)\to0$ as $(k,m)\to(0,0)$ with $k,m>0$.
\item The set of limit points of $\nu$ at the origin is exactly $[\frac7{81},\frac{10}{81}]$, and $\nu$ has no limit there.
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: \lean{R12.E12C.Reader.gradient_coefficient}, and for the value of $\kappa_0$ \lean{R12.E12C.Grad.kernel_local}. The statement there takes $X_1,X_0$ as any functions that satisfy the definition of the responses; by Theorem~\ref{thm:ident} there is exactly one such pair. In Lean the responses in this theorem and in Theorems~\ref{thm:ray}, \ref{thm:iter} and~\ref{thm:wave} are those of the second version of the definition, with finite sets of plane waves; by Theorem~\ref{thm:ident}(b) they are the same numbers. For all plane waves the limits along rays and the limit points are also the case $g(s)=s/(1+s)$ of Theorem~\ref{thm:regdet}(c). That theorem also gives the limit $\kappa_0(m)$, with the same value, for every $m>0$; the condition $m<1$ here and in Theorems~\ref{thm:iter}(b) and~\ref{thm:wave}(a) comes from the files cited there.

The number $12$ in (b) is made of two parts that are worth separating. Since $\kappa=\pi I/f^2$ and $1/f(k)^2=1+k^2/6+O(k^4)$, the coefficient of $k^2$ in $\kappa/\pi$ is $\Kc+\frac16\Iloc$, and $\Iloc(m)\to-1$ as $m\to0$. Multiplication by $-\frac89$, which is what~\eqref{eq:nudef} asks for, gives $\nu\approx\frac8{54}-\frac89\Kc=(12-72\,\Kc)/81$. So the end $\Kc=\frac1{36}$ belongs to $\nu=\frac{10}{81}$ and the end $\Kc=\frac5{72}$ to $\nu=\frac7{81}$. The relation is a limit and not an identity, because $f$ depends on $k$.

\subsection{The crossover function}

\begin{theorem}[Limit along a ray]\label{thm:ray}
For real $c$ let
\begin{equation}\label{eq:F}
F(c)=\frac1{36}+\frac16\int_0^1\frac{(1-t)^3}{1+c^2t^2}\,dt,\qquad \nu_\ast(c)=\frac{12-72F(c)}{81}.
\end{equation}
For every $c>0$, as $m\to0+$,
\[ \Kc(cm,m)\to F(c)\qquad\text{and}\qquad \nu(cm,m)\to\nu_\ast(c). \]
Moreover $\nu(k,m)-\nu_\ast(k/m)\to0$ as $(k,m)\to(0,0)$ with $k,m>0$ in any manner.
\end{theorem}

\smallskip\noindent Lean: \lean{R14.E14C.Reg.yukawa_ray}, \lean{R16.Y16C.Speed.ray_nu}; for the last statement \lean{R12.E12C.Grad.mu_F}. The function $\nu_\ast$ is~\eqref{eq:nuray}. The integrand in~\eqref{eq:F} decreases strictly in $c$ for $0<t<1$, so on $c\ge0$ the function $F$ decreases strictly from $F(0)=\frac5{72}$ to its limit $\frac1{36}$, and $\nu_\ast$ increases strictly from $\frac7{81}$ to its limit $\frac{10}{81}$ and takes every value strictly between (Figure~\ref{fig:cross}). These monotonicity statements are on paper. The integral is elementary: for $c>0$
\[ \int_0^1\frac{(1-t)^3}{1+c^2t^2}\,dt=\frac5{2c^2}+\Bigl(1-\frac3{c^2}\Bigr)\frac{\arctan c}c-\frac{3c^2-1}{2c^4}\ln(1+c^2), \]
which at $c=1$ is $\frac52-\frac\pi2-\ln2$ (the general formula is on paper, the value at $c=1$ is in Lean). When the wave number equals the screening and both tend to zero, $81\,\nu$ tends to $81\,\nu_\ast(1)=7.1673$ (four decimals).

\begin{figure}[t]
\centering
\IfFileExists{fig-crossover.pdf}{\includegraphics[width=0.62\textwidth]{fig-crossover.pdf}}{\fbox{figure to come}}
\caption{The gradient coefficient along $k=cm$, multiplied by $81$, against $c$ on a logarithmic axis. Solid: Yukawa screening, $12-72F(c)$ with $F$ from~\eqref{eq:F} (Theorem~\ref{thm:ray}). Dashed: $12-72\,\Phi_g(c)$ for the cut-off $e^{-(r/R)^4}$ of the Coulomb interaction with $m=1/R$, Eq.~\eqref{eq:series} and Corollary~\ref{cor:cut}. Both curves run from $7$ to $10$ (grey lines); they cross at $c=3.76$ (numerical). Open circles: four values cited from Liao~\cite{Liao26}, as in Table~\ref{tab:liao}. The curves were computed by numerical quadrature of the two formulas.}\label{fig:cross}
\end{figure}

\medskip\noindent\emph{Idea of the proof.} Let $\widetilde T(k,y)=T(k,y)+\frac y4$ for $y<4$ and $\widetilde T=T$ for $y\ge4$. The subtracted density $-\frac y4$ on $y<4$ is that of the uniform gas and gives exactly $\Iloc$, so that
\[ k^2\,\Kc(k,m)=\int_0^{(2+k)^2}\frac{\widetilde T(k,y)}{y}\,g\Bigl(\frac y{m^2}\Bigr)dy,\qquad g(s)=\frac s{1+s}. \]
For the bare interaction, $g=1$, the integral is $\frac{k^2}{36}+O(k^4)$. What screening changes is the integral of $\widetilde T(1-g)/y$, and $1-g$ is concentrated at $y$ of order $m^2$. For small $y$ the density is explicit, and for $Q=\sqrt y<k$ it is to leading order
\[ \widetilde T(k,Q^2)\approx-\frac{kQ}{12}\Bigl(1-\frac Qk\Bigr)^3 . \]
Inserting this and putting $Q=kt$ gives $k^2\cdot\frac16\int_0^1(1-t)^3\bigl(1-g(k^2t^2/m^2)\bigr)dt$, which is $k^2(F(c)-\frac1{36})$ with $c=k/m$. The remaining regions, $k\le Q\le2-k$ and the edge $2-k\le Q\le2+k$, contribute $o(k^2)$ when $k$ and $m$ are small. So the whole effect comes from momentum transfers smaller than the wave number of the modulation, which in position space means, heuristically, from pairs of electrons whose distance is at least of the order of the wavelength. This is why the ratio $k/m$ decides, and why it goes on deciding however small $k$ and $m$ are. Liao~\cite{Liao26} (p.~6) reaches the same conclusion for a cut-off in position space.

\begin{proposition}[Speed of the crossover]\label{prop:speed}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For every $c>0$,
\[ \frac{\pi}{12c}-\frac{2+3\ln(1+c^2)}{12c^2}\ \le\ F(c)-\frac1{36}\ \le\ \frac\pi{12c}. \]
\item For every real $c$,
\[ \frac{c^2}{360}-\frac{c^4}{1680}\ \le\ \frac5{72}-F(c)\ \le\ \frac{c^2}{360}. \]
\item Let $\delta>0$. If $c\ge\frac1{4\delta}$ then $|\nu_\ast(c)-\frac{10}{81}|<\delta$. If $0<c\le20\sqrt\delta$ then $|\nu_\ast(c)-\frac7{81}|<\delta$.
\end{enumerate}
\end{proposition}

\smallskip\noindent Lean: \lean{R16.Y16C.Speed.yukawa_far}, \lean{yukawa_near}, \lean{within}. By (a) and (b), $c\,(F(c)-\frac1{36})\to\frac\pi{12}$ as $c\to\infty$ and $(\frac5{72}-F(c))/c^2\to\frac1{360}$ as $c\to0+$ (\lean{yukawa_rates}); for $\nu_\ast$ the constants are $\frac{2\pi}{27}$ and $\frac1{405}$. The approach to $10/81$ is slow: with (c), $\nu_\ast$ is within $1/1000$ of $\frac{10}{81}$ from $c=250$ on, that is, when the screening length is $250$ times $1/k$; and it is within $1/1000$ of $\frac7{81}$ for $c\le\frac12$. The proposition is about the limit function and gives no error bound at finite $k$ and $m$.

\subsection{Iterated limits, and the coefficient at fixed screening}

\begin{theorem}[Both iterated limits]\label{thm:iter}
Let $\nu$ be as in Theorem~\ref{thm:nu}.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For $0<k\le\frac12$ the limit $\nu(k,0+)=\lim_{m\to0+}\nu(k,m)$ exists, and $\nu(k,0+)\to\frac{10}{81}$ as $k\to0+$.
\item For $0<m<1$ the limit $\nu(0+,m)=\lim_{k\to0+}\nu(k,m)$ exists, and $\nu(0+,m)\to\frac7{81}$ as $m\to0+$.
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: \lean{R15.X15D.Inner.inner_limits}. The inner limits need an argument of their own: from Theorem~\ref{thm:ray} one gets only that $\nu(k,m)$ is close to $\frac{10}{81}$ for small $k$ and then all sufficiently small $m$, and similarly for the other order. Theorem~\ref{thm:wave} gives $\nu(0+,m)$ in closed form.

\begin{theorem}[Coefficient of $k^2$ at fixed screening]\label{thm:fixedm}
For every $m>0$, as $k\to0+$, $I(k,m)\to\Iloc(m)$ and
\begin{equation}\label{eq:b}
\frac{I(k,m)-\Iloc(m)}{k^2}\ \to\ b(m)=\frac{40-6m^2-3m^4}{36\,(m^2+4)^2}+\frac{m^2}{48}\ln\Bigl(1+\frac4{m^2}\Bigr).
\end{equation}
\end{theorem}

\smallskip\noindent Lean: \lean{R16.Y16B.Final.response_coefficient}. As $m\to0+$, $b(m)\to\frac{40}{576}=\frac5{72}$. The coefficient $\nu$ at fixed $m$ is not $(12-72\,b(m))/81$: the relation in Theorem~\ref{thm:nu}(b) is a limit in which $m$ also goes to zero. The next theorem has the exact value.

\begin{theorem}[Wave vector first: the value, and the failure of uniformity]\label{thm:wave}
Let $\nu$ be as in Theorem~\ref{thm:nu}, and for $m>0$ let
\begin{equation}\label{eq:M}
\nu_0(m)=-\frac89\Bigl(b(m)+\frac16\,\Iloc(m)\Bigr).
\end{equation}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For $0<m<1$, $\nu(k,m)\to\nu_0(m)$ as $k\to0+$. As $m\to0+$, $\nu_0(m)\to\frac7{81}$.
\item For every $c>0$, as $m\to0+$,
\[ \nu(cm,m)-\nu_0(m)\ \to\ \nu_\ast(c)-\frac7{81},\qquad \frac{c^2}{405}-\frac{c^4}{1890}\le\nu_\ast(c)-\frac7{81}\le\frac{c^2}{405}. \]
\item If $0<c\le1$, then for all sufficiently small $m>0$
\[ \frac{c^2}{600}<\nu(cm,m)-\nu_0(m)<\frac{c^2}{400}. \]
\item The convergence in (a) is not uniform in $m$ near zero: it is false that for every $\epsilon'>0$ there is $\delta>0$ with $|\nu(k,m)-\nu_0(m)|<\epsilon'$ for all $0<k<\delta$, $0<m<\delta$.
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: \lean{R17.Z17C.Final.wave_first}, \lean{M_tendsto}. For the response itself, $\Kc(cm,m)-b(m)\to F(c)-\frac5{72}$ as $m\to0+$ (\lean{response_ray}).

At fixed $m$ the response is $\Iloc(m)+b(m)k^2$ up to terms that are small against $k^2$ as $k\to0$, and nothing singular is visible in these two terms. The singular behaviour is in the lack of uniformity. Along each ray $k=cm$ with $0<c\le1$, once $m$ is small, the coefficient exceeds its wave-vector-first value by between $c^2/600$ and $c^2/400$. The threshold in $m$ may depend on $c$. Along such a ray the difference has a positive limit, so no bound of the form $Ck^2$ holds uniformly near $(0,0)$. This is the failure of the two limits to commute in quantitative form. It is not an estimate of the remainder as $k\to0$ at fixed $m$. That the coefficients of the next orders at fixed screening diverge as the screening is removed is reported by Svendsen and von Barth~\cite{SvB95,SvB96}, by the abstracts; part~(b) fits this, since for small $k/m$ the difference is close to $k^2/(405\,m^2)$. The coefficient of $k^4$ at fixed $m$, and an upper bound on $|\nu(k,m)-\nu_0(m)|$ that is uniform in $k$ and $m$, are not proved.

At finite $k$ and $m$ the coefficient need not lie between the two published values: $81\,\nu(0+,m)=6.76$ at $m=0.1$. The number depends on the choice named after Definition~\ref{def:nu}: with the screened local energy as the scale it would be $8.19$ at $m=0.1$, inside the interval, and $10.48$ at $m=0.5$, outside it (numerical, on paper). The interval $[\frac7{81},\frac{10}{81}]$ describes the limit $k,m\to0$.

\section{No regulator}\label{sec:bare}

The exchange energy of electrons is defined with the Coulomb interaction. In the box this needs no screening at all: the Fourier coefficients $4\pi/|q|^2$ are finite for $q\ne0$, and the coefficient at $q=0$ is a number $c_0$ that one may choose. The infinite-volume limit is where the singularity at $q=0$ could cause trouble. The next theorem says that it does not.

Put $k_\pm=1\pm\frac k2$ and $\ell=\ln(k_+/k_-)$, and let
\begin{multline}\label{eq:closed}
I(k)=\frac1{2k^2}\Bigl\{k_+\ell^2\Bigl(\frac{k_-\ell}3+k_+\Bigr)\\
+\int_{k_-^2}^{k_+^2}\frac{\ln(x/k_-^2)}{x-k_-^2}\Bigl(\frac{k_-k_+}2\ln\frac x{k_+^2}-k\Bigr)dx\Bigr\}.
\end{multline}
This is our transcription of Eq.~(3) of~\cite{Qian15}, multiplied by $\pi^3$. Qian proves (his Section~VI) that it equals the closed form of Engel and Vosko, Eq.~(29) of~\cite{EV90} (p.~4945), at their variable $Q=k/2$; we have checked this numerically.

\begin{theorem}[Bare Coulomb interaction]\label{thm:bare}
Take the interaction $v_0$ with an arbitrary value $c_0$ at $q=0$, and all plane waves of the box.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For every $L>0$ and $M\ge1$ there are unique coefficients $E,D$ of the box, and they are the same for every $c_0$.
\item Let $0<k\le\frac12$. The infinite-volume responses exist, are unique, and do not depend on $c_0$: $X_1(k)=I(k)/\pi^3$ and $X_0(k)=-f(k)/\pi^2$. Moreover $\Pi_1(k,0;w)\to I(k)/\pi^3$ as $w\to0$ in the upper half plane.
\item The kernel $X_1(k)/X_0(k)^2$ tends to $-\pi$ as $k\to0+$, which is the local density value. If for $0<k\le\frac12$ the number $\nu(k)$ is chosen so that the gradient functional with $\mu=\nu(k)$ has on the density $n_0+a\cos kz$ the second-order energy of the determinants,
\[ \lim_{a\to0}\frac{\mathcal G_{\nu(k)}(k,a)-\mathcal G_{\nu(k)}(k,0)}{a^2}=\frac14\,\frac{X_1(k)}{X_0(k)^2}, \]
then $\nu(k)\to\frac{10}{81}$ as $k\to0+$. The same holds if $\nu(k)$ is defined by~\eqref{eq:nudef} with $\kappa=X_1/X_0^2$ and $\kappa_0=-\pi$.
\item For $0<k\le\frac12$ there is a constant $C(k)$ such that, for every $m>0$, every $j\ge1$ and every $c_0$, the coefficients $E^{(m)},D^{(m)}$ for $v_m$ and $E,D$ for $v_0$ in the box of side $2\pi j/k$ satisfy
\[ |E-E^{(m)}|\le C(k)\,m^{1/4},\qquad D=D^{(m)} . \]
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: \lean{R16.Y16A.Reader.box_coefficients}, \lean{response_bare}, \lean{gradient_coefficient}, \lean{screening_uniform}. In (c) the gradient functional is matched to the whole second-order energy, local part included, so no screened quantity and no limit in $m$ enters at any point. The sum in~\eqref{eq:ex} converges absolutely for $v_0$ too. For lowest orbitals at small $\eps$ and $c_0\ge0$ this is part of the Lean theorem behind Theorem~\ref{thm:first}(b); in general it follows on paper by comparison with $v_m$: for $q\ne0$ in the box, $v_0(q)\le(1+(mL/2\pi)^2)\,v_m(q)$, and the terms with $q=0$ add up to $c_0\sum_{a,b}|\gamma_{ab}|^2$.

\medskip\noindent\emph{Idea of the proof.} The term with $q=0$ in~\eqref{eq:ex} is $-c_0L^{-6}\sum_{a,b}|\gamma_{ab}|^2=-c_0L^{-6}N(L)$ for every determinant, so it drops out of differences. For the rest, for $q\ne0$, $0\le v_0(q)-v_m(q)\le4\pi\,m^{1/4}\,(|q|^2)^{-9/8}$. The reflection used for Theorem~\ref{thm:ident} removes the small denominators, and Young's inequality with exponents adapted to that power leaves two lattice sums that are bounded uniformly in $j$. This gives (d). Since the bound does not depend on the size of the box, the limits $m\to0$ and $j\to\infty$ can be exchanged, and (b) follows from the screened case.

\begin{remark}[Prescriptions]\label{rem:presc}
The Comment~\cite{Com26} says that calculations with the bare interaction need a principal value or another prescription for their singular integrals. In the definition used here no prescription is chosen. The coefficients of each box exist and are unique, and along boxes whose side is a multiple of the wavelength they converge to $I(k)/\pi^3$ and $-f(k)/\pi^2$, the first being the value of the closed form of Engel and Vosko and of Qian; the small denominators are handled by the reflection symmetry that the plane waves of the box have. This does not show that other ways of taking the volume to infinity give the same limit.

The same number is reached without a box. For $\mathrm{Im}\,w>0$ no denominator in~\eqref{eq:eq4} vanishes, and with the bare interaction the integrand is absolutely integrable (on paper: for fixed $w$ it is bounded by a constant times $|p-p'|^{-2}$ on a bounded set). By Theorem~\ref{thm:bare}(b), for $0<k\le\frac12$ the integral tends to $I(k)/\pi^3$ however $w$ tends to $0$ in the upper half plane. That a principal value can be avoided has been said before: by its abstract, Chevary and Vosko~\cite{CV90} remove the need for it by the restrictions of the Pauli principle, and Perdew et al.~\cite{Per26} (p.~10) say that the analytical derivation of Engel and Vosko needs no regularisation.
\end{remark}

\begin{proposition}[Static values as the screening is removed]\label{thm:static}
For every $0<k<2$ there are numbers $S_k(m)$, $m\ge0$, such that $\Pi_1(k,m;w)\to S_k(m)$ as $w\to0$ in the upper half plane, and $S_k(m)\to S_k(0)$ as $m\to0+$.
\end{proposition}

\smallskip\noindent Lean: \lean{R14.E14D.Bare.static_unscreen}. For $0<k\le\frac12$, $\pi^3S_k(0)=I(k)=\int_0^{(2+k)^2}T(k,y)\,y^{-1}dy$, and this is the limit of $I(k,m)$ as $m\to0+$ (\lean{bare_value}, \lean{bare_closed}); as $k\to0+$, $(I(k)+1)/k^2\to\frac1{36}$ (\lean{bare_coefficient}), which is contained in the expansion of Engel and Vosko (Eq.~(30)).

Theorems~\ref{thm:nu} and~\ref{thm:bare} are compatible, and together they locate the two values. For each fixed $k$ the screened coefficient tends to the bare one as $m\to0$. This convergence is not uniform in $k$: by Theorem~\ref{thm:ray}, however small $m$ is, wave numbers of the order of $m$ and below still see the screening.

This bears on a question asked in the Comment~\cite{Com26}: why the unscreened result should be preferred when a screening length comparable to the size of the observable universe, which laboratory experiments could not tell from an infinite one, gives Sham's value. In the terms used here, a fixed small $m$ gives a coefficient near $\frac7{81}$ only for modulations with $k$ small against $m$, that is, with wavelengths long against that screening length. For modulations with $k$ large against $m$ the coefficient is close to $\frac{10}{81}$: along $k=cm$ the limit differs from $\frac{10}{81}$ by at most $\frac{2\pi}{27c}$. The screened and the bare interaction therefore give nearly the same coefficient for slow modulations that are short on the scale of the screening length. Liao~\cite{Liao26} (p.~6) gives the same answer to the same question, for a cut-off in position space and from classical orbits.

\section{Real and complex frequency}\label{sec:freq}

The definition of Section~\ref{sec:setting} is static. The response integral is usually written at a real frequency $\omega$ with an infinitesimal imaginary part, and one may ask whether the static value is the limit of the values at small real frequency. The denominators in~\eqref{eq:eq4} vanish on surfaces in momentum space when $w$ is real, so this is not automatic.

\begin{theorem}[Boundary values and the static limit]\label{thm:freq}
Let $0<k<2$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Let $m\ge0$. There are $r>0$, a constant $C$ and a function $P_0$ on the real line such that for real $|\omega|<r$ the limit $\lim_{\eta\to0+}\Pi_1(k,m;\omega+i\eta)=P_0(\omega)$ exists. The function $P_0$ is continuous at $0$, with $|P_0(\omega)-P_0(0)|\le C\sqrt{|\omega|}$ for $|\omega|<r$, and $|\Pi_1(k,m;w)-P_0(0)|\le C\sqrt{|w|}$ for $\mathrm{Im}\,w>0$, $|w|<r$.
\item There are $r>0$ and $C\ge0$ that do not depend on $m\ge0$ such that $\Pi_1(k,m;\cdot)$ extends from $\{\mathrm{Im}\,w>0,|w|<r\}$ to the closed half disc $\{\mathrm{Im}\,w\ge0,|w|<r\}$ as a function $V$ with $|V(w)-V(w')|\le C\sqrt{|w-w'|}$.
\item If in addition $k\le\frac12$ and $m>0$, then $\pi^3P_0(0)=I(k,m)$; that is, $\pi^3\,\Pi_1(k,m;w)\to I(k,m)$ as $w\to0$ in the upper half plane, with no condition on the direction.
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: \lean{R12.E12B.Final.real_frequency_limit}, \lean{boundary_extension}; \lean{R13.E13A.LinkPi1.full_limit}, \lean{boundary_value}. For $m=0$ and $k\le\frac12$ the same limit is in Theorem~\ref{thm:bare}(b).

The exponent $\frac12$ in the theorem is what the Lean proof gives and is not sharp. For the bare interaction there is a more precise result on paper (post \post{myb77062-b609jg} of the table). The boundary value exists at every real frequency except the four thresholds $\omega=\pm k(1\pm\frac k2)$, where its modulus diverges logarithmically. Near zero the distance to the static value is at most $C_k|w|(1+\ln(1/|w|))^3$. It is not $O(|w|)$: along the imaginary axis, with $w=ik\eta$,
\[ \pi^3\bigl(\Pi_1(k,0;ik\eta)-P_0(0)\bigr)=\pi\Bigl(\frac{\operatorname{artanh}(k/2)}{k/2}-1\Bigr)\,\eta\ln\frac1\eta+O(\eta),\qquad \eta\to0+ . \]
A model of the other vendor has rederived this result and found that it holds (Section~\ref{sec:checked}). Parts of it are in the literature: Qian~\cite{Qian16} gives the imaginary part at all frequencies in closed form, with the logarithmic divergence of the real part at the edges and the remark that the imaginary part behaves like $\omega\ln\omega$ at small $\omega$.

\paragraph{The reduced double integral.} Eq.~(7) of~\cite{Qian15} reduces the static integral to one over two variables that both cross a zero of the denominator, and the Comment~\cite{Com26} asks how such zeros are to be excluded; the route of this paper never splits the integral in this way. Estimates near the corner where both variables vanish, and the limits of the integral over squares next to the corner as they shrink to it, are in posts \post{myb48uzb-vn3u81}, \post{myb4d9tu-bx3ag1} and \post{myb4d9bb-yxgwbd}.

\section{A class of regulators}\label{sec:reg}

\subsection{The class and the response}

Yukawa screening is one way to cut off the Coulomb interaction at long distance. Consider instead
\begin{equation}\label{eq:vg}
v_{g,m}(q)=\frac{4\pi}{|q|^2}\,g\Bigl(\frac{|q|^2}{m^2}\Bigr),
\end{equation}
where $g$ is a real function on $[0,\infty)$ that tends to $1$ at infinity, so that the interaction is Coulomb at momentum transfers large against $m$. Yukawa screening is $g(s)=s/(1+s)$, the bare interaction is $g=1$, and $g(s)=1-e^{-s/4}$ is the short-range interaction $\mathrm{erfc}(mr)/r$ (on paper).

\begin{definition}[Regulator]\label{def:reg}
A \emph{regulator} is a Borel measurable bounded function $g$ on $[0,\infty)$ with $g(s)\to1$ as $s\to\infty$ that varies slowly at infinity in the following sense: for every $\epsilon'>0$ there is $S>0$ with $|g(s')-g(s)|\le\epsilon'(s'/s-1)$ whenever $S\le s\le s'$.
\end{definition}

No condition is imposed near $s=0$, and $g$ may take values outside $[0,1]$. The last condition holds if $g$ is constant from some point on, or if $g$ is differentiable for large $s$ with $s\,g'(s)\to0$ (\lean{R14.E14C.Ends.regulator_of_eventually_one}, \lean{regulator_of_deriv}).

For bounded Borel measurable $g$ let $\Pi_1^g(k,m;w)$ be the integral~\eqref{eq:eq4} with $v_{g,m}(p-p')$ in place of the screened interaction, and let
\begin{equation}\label{eq:Kg}
I_g(k,m)=\int_0^{(2+k)^2}\!\!\frac{T(k,y)}y\,g\bigl(\tfrac y{m^2}\bigr)dy,\quad K_g(k,m)=\frac1{k^2}\Bigl(I_g(k,m)+\frac14\int_0^4g\bigl(\tfrac y{m^2}\bigr)dy\Bigr).
\end{equation}

\begin{theorem}[Static limit for a general interaction]\label{thm:regstatic}
Let $g$ be Borel measurable and bounded on $[0,\infty)$, $0<k\le\frac12$, $m>0$ and $\theta>0$. As $w\to0$ with $\mathrm{Im}\,w>0$ and $\mathrm{Im}\,w\ge\theta|w|$, $\pi^3\,\Pi_1^g(k,m;w)\to I_g(k,m)$. For every $m>0$ the limit of $I_g(k,m)$ as $k\to0+$ is $-\frac14\int_0^4g(y/m^2)\,dy$.
\end{theorem}

\smallskip\noindent Lean: \lean{R15.X15E.Static.static_limit}, \lean{static_eq}, \lean{local_term}. So $K_g$ is the coefficient of $k^2$ in the static response integral after its local term, exactly as $\Kc$ is for Yukawa screening, and $K_g=\Kc$ for $g(s)=s/(1+s)$ (\lean{R14.E14C.Reg.yukawa_resp}).

The next two theorems are about the response integral~\eqref{eq:eq4} with the interaction $v_{g,m}$. Theorem~\ref{thm:regdet} says that for continuous $g$ this integral is the coefficient of the box determinants, as Theorems~\ref{thm:ident} and~\ref{thm:bare} do for the Yukawa and the bare interaction.

\subsection{Crossover functions and limit points}

\begin{theorem}[Crossover function of a regulator]\label{thm:regray}
Let $g$ be a regulator and for $c\ge0$ let
\begin{equation}\label{eq:Phi}
\Phi_g(c)=\frac1{36}+\frac16\int_0^1(1-t)^3\bigl(1-g(c^2t^2)\bigr)\,dt .
\end{equation}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $K_g(k,m)-\Phi_g(k/m)\to0$ as $(k,m)\to(0,0)$ with $k,m>0$ in any manner. In particular $K_g(cm,m)\to\Phi_g(c)$ as $m\to0+$ for every $c>0$.
\item The set of limit points of $K_g$ at the origin is the closure of $\{\Phi_g(c):c>0\}$.
\item $\Phi_g(c)\to\frac1{36}$ as $c\to\infty$. If $g(s)\to g_0$ as $s\to0+$, then $\Phi_g(c)\to\frac1{36}+\frac{1-g_0}{24}=\frac5{72}-\frac{g_0}{24}$ as $c\to0+$.
\item If the regulator is removed first, the value is the bare one: for $0<k\le\frac12$, $K_g(k,m)\to(I(k)+1)/k^2$ as $m\to0+$, with $I(k)$ from~\eqref{eq:closed}, and this number differs from $\frac1{36}$ by at most $k^2/15$.
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: (a), (b) \lean{R15.X15E.Static.ray_limit}, \lean{limit_points}, \lean{same_limit_points} for the integral and \lean{R14.E14C.Reg.uniform}, \lean{ray_limit}, \lean{limit_points} for~\eqref{eq:Kg}; (c), (d) \lean{R16.Y16C.Ends.far_end}, \lean{near_end}, \lean{regulator_first}. The proof is the one sketched after Theorem~\ref{thm:ray} with $1-g$ in place of $m^2/(y+m^2)$; the condition of slow variation is used only at the edge $y\approx4$, where $\widetilde T(k,y)/y$ is not small but lives on an interval of length $8k$.

The end $\frac1{36}$ is common to all regulators, and corresponds to $\frac{10}{81}$. The other end depends on the regulator only through its limit at zero. If $|1-g(s)|\le A/(1+s)$ for all $s>0$, then $|\Phi_g(c)-\frac1{36}|\le A\pi/(12c)$, and if $|g(s)-g_0|\le Bs$ for all $s>0$, then $\Phi_g(c)$ differs from its limit at $0$ by at most $Bc^2/360$ (\lean{far_rate}, \lean{near_rate}).

\begin{theorem}[Which intervals occur]\label{thm:regint}
Let $g$ be a regulator with $g(s)\to g_0$ as $s\to0+$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $g_0\le g(s)\le1$ for all $s>0$, the set of limit points of $K_g$ at the origin is exactly $[\frac1{36},\ \frac5{72}-\frac{g_0}{24}]$.
\item In particular, if $g_0=0$ and $0\le g\le1$, it is $[\frac1{36},\frac5{72}]$, the same as for Yukawa screening.
\item Without the bounds on $g$ more can happen. For real numbers $g_0,p,q$ there is a regulator with limit $g_0$ at $0+$ whose set of limit points is $[p,q]$ if and only if both $\frac1{36}$ and $\frac5{72}-\frac{g_0}{24}$ lie in $[p,q]$.
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: \lean{R14.E14C.Ends.limit_points_between}, \lean{same_ends}, \lean{R14.E14C.Range.which_intervals}.

\begin{theorem}[The box determinants with a general interaction]\label{thm:regdet}
Take the interaction $v_{g,m}$ in the box, with an arbitrary value at $q=0$, and all plane waves.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $g$ is bounded on $[0,\infty)$, then for every $L>0$ and $M\ge1$ the coefficients of the box exist, are unique, and do not depend on the value at $q=0$.
\item If $g$ is bounded and continuous on $[0,\infty)$, $0<k\le\frac12$ and $m>0$, then the infinite-volume responses exist, are unique, and do not depend on the value at $q=0$. They are $X_1=I_g(k,m)/\pi^3$ and $X_0=-f(k)/\pi^2$.
\item Let $g$ be a regulator that is continuous on $[0,\infty)$. As $k\to0+$ at fixed $m>0$ the kernel $X_1/X_0^2$ tends to $-\frac\pi4\int_0^4g(y/m^2)\,dy$. Let $\nu_g(k,m)$ be defined by~\eqref{eq:nudef} from this kernel and this limit. Then for every $c>0$
\[ \nu_g(cm,m)\to\frac{12-72\,\Phi_g(c)}{81}\qquad(m\to0+), \]
and the set of limit points of $\nu_g$ at the origin is the closure of the set of these values. If $g(0)\le g(s)\le1$ for all $s>0$, it is exactly $\bigl[\frac{7+3g(0)}{81},\frac{10}{81}\bigr]$.
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: \lean{R17.Z17A.Reader.box_coefficients}, \lean{response_general}, \lean{gradient_coefficient}; that the Yukawa and the bare interaction are the cases $g(s)=s/(1+s)$ and $g=1$ is \lean{known_interactions}. A regulator with a jump, such as a sharp cut-off in momentum, is covered by (a) but not by (b) and (c).

\subsection{Cut-offs in real space}

A regulator often comes as a factor in position space: the interaction $1/r$ is replaced by $\chi(r/R)/r$, where the profile $\chi$ falls from $1$ to $0$. Let $\chi$ be locally absolutely continuous on $[0,\infty)$ with $\chi(0)=1$ and $\chi(u)\to0$ as $u\to\infty$, and let $\varrho=-\chi'$ satisfy the conditions of Corollary~\ref{cor:cut}. With $m=1/R$, radial integration and integration by parts give the Fourier transform of $\chi(r/R)/r$ at $q\ne0$, taken as a limit over growing balls where the integral is not absolutely convergent. It is $v_{g,m}$ with $g=g_\varrho$,
\begin{equation}\label{eq:grho}
g_\varrho(s)=1-\int_0^\infty\varrho(u)\cos(\sqrt s\,u)\,du ,
\end{equation}
a computation we do on paper. The next statement starts from~\eqref{eq:grho}.

\begin{corollary}[Every decreasing cut-off has the full interval]\label{cor:cut}
Let $\varrho$ be a real function such that $\varrho$ and $u\varrho(u)$ are integrable on $(0,\infty)$, $\int_0^\infty\varrho=1$, and $u\varrho(u)$ is differentiable on $[0,\infty)$ with integrable derivative (for the derivative at $0$, $\varrho$ may be extended to negative $u$). Let $w_3(x)=\int_0^1(1-t)^3\cos(xt)\,dt$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $g_\varrho$ is a regulator. It is continuous on $[0,\infty)$, and $g_\varrho(0)=0$.
\item For every $c\ge0$, $\displaystyle\Phi_{g_\varrho}(c)=\frac1{36}+\frac16\int_0^\infty\varrho(u)\,w_3(cu)\,du$.
\item If $\varrho\ge0$, then $\frac1{36}\le\Phi_{g_\varrho}(c)\le\frac5{72}$ for every $c\ge0$. The set of limit points of $K_{g_\varrho}$ at the origin is exactly $[\frac1{36},\frac5{72}]$, and that of $12-72\,K_{g_\varrho}$ is exactly $[7,10]$.
\item Let $\nu_{g_\varrho}$ be the gradient coefficient of the box determinants for the interaction $v_{g_\varrho,m}$, as in Theorem~\ref{thm:regdet}(c). For every $c>0$, as $m\to0+$,
\[ \nu_{g_\varrho}(cm,m)\ \to\ \frac1{81}\Bigl(10-12\int_0^\infty\varrho(u)\,w_3(cu)\,du\Bigr), \]
and if $\varrho\ge0$ the set of limit points of $\nu_{g_\varrho}$ at the origin is exactly $[\frac7{81},\frac{10}{81}]$.
\end{enumerate}
\end{corollary}

\smallskip\noindent Lean: \lean{R17.Z17B.Cutoff.cutoff_regulator}, \lean{cutoff_formula}, \lean{cutoff_bounds}, \lean{cutoff_limit_points}; for the continuity in (a), and for (d), \lean{R17.Z17E.Box.cutoff_continuous}, \lean{cutoff_box_rays}, \lean{cutoff_box_limit_points}. Part (b) needs only that $\varrho$ is integrable with integral $1$. The condition $\varrho\ge0$ says that the profile decreases. Then $0\le w_3\le\frac14$ gives the bounds in~(c), although $g_\varrho$ itself may exceed $1$, so that Theorem~\ref{thm:regint}(b) need not apply.

\subsection{Examples}

Table~\ref{tab:reg} lists examples. The last column gives the limit points of $12-72K_g$. For the continuous regulators of the table, which are all but the sharp cut-off in the fourth row, these are the limit points of $81\,\nu_g$, by Theorem~\ref{thm:regdet}; at finite $k$ and $m$ the two functions differ. For the sharp cut-off the column concerns the response integral only, because its identification with the box determinants is not proved. That $1-e^{-s/4}$ is a regulator follows on paper from the second criterion after Definition~\ref{def:reg}; for the sharp cut-off the class membership and the interval are in Lean. That the function in the last row is a regulator is also on paper.

\begin{table}[h]
\caption{Examples of regulators. The third column gives the integral of $(1-t)^3(1-g(c^2t^2))$ over $0<t<1$, from which $\Phi_g=\frac1{36}+\frac16(\cdot)$; the entries are elementary consequences of~\eqref{eq:Phi}. The last column is the set of limit points of $12-72K_g$.}\label{tab:reg}
\begin{tabular}{@{}llll@{}}
\toprule
Interaction & $g(s)$ & Crossover integral & Limit points\\
\midrule
bare & $1$ & $0$ & $\{10\}$\\
Yukawa, $e^{-mr}/r$ & $s/(1+s)$ & $\int_0^1\frac{(1-t)^3}{1+c^2t^2}dt$ & $[7,10]$\\
short range, $\mathrm{erfc}(mr)/r$ & $1-e^{-s/4}$ & $\int_0^1(1-t)^3e^{-c^2t^2/4}dt$ & $[7,10]$\\
no transfers with $|q|\le m$ & $0$ for $s\le1$, else $1$ & $\frac14$; $\ \frac14\bigl(1-(1-\frac1c)^4\bigr)$ if $c>1$ & $[7,10]$\\
half of the tail kept & $\frac12+\frac12\,\frac s{1+s}$ & $\frac12\int_0^1\frac{(1-t)^3}{1+c^2t^2}dt$ & $[\frac{17}2,10]$\\
\botrule
\end{tabular}
\end{table}

The table shows in what sense the two published values are robust and in what sense the crossover is not. All regulators that remove the interaction completely at long distance and stay between $0$ and the Coulomb value have the same two ends. Between them the curve depends on the regulator, so a statement such as ``at $k=m$ the coefficient is $7.17/81$'' is a statement about Yukawa screening.

\section{Applications}\label{sec:app}

\subsection{A numerical crossover curve}\label{sec:liao}

Liao~\cite{Liao26} computes the second-order exchange energy of a slowly varying system from classical orbits. In one figure of that preprint (Fig.~1(b), p.~5) the Coulomb interaction is cut off at a distance $R$ by the factor $\chi(r/R)$ with $\chi(s)=e^{-s^4}$, and $81\mu$ is plotted against $R/L$, where $1/L$ is the wave number of the modulation. The curve starts at $7$ for $R\ll L$ and, for a weak cosine potential, ends close to $10$. The curve is computed there from an integral over classical orbits (its Eq.~(12)); no closed form is given. Equation~\eqref{eq:Phi} supplies one for a weak modulation.

Here $\varrho(u)=-\chi'(u)=4u^3e^{-u^4}$, which is positive and satisfies the conditions of Corollary~\ref{cor:cut}. With $m=1/R$ and $c=k/m=R/L$, the corollary says that $81\,\nu_{g_\varrho}(cm,m)$, for the box determinants with the interaction $v_{g_\varrho,m}$, tends as $m\to0+$ to
\begin{align}
12-72\,\Phi_{g_\varrho}(c)&=10-12\int_0^\infty4u^3e^{-u^4}\,w_3(cu)\,du\notag\\
&=10-72\sum_{n=0}^\infty\frac{(-1)^n\,\Gamma(\frac n2+1)}{(2n+4)!}\,c^{2n}, \label{eq:series}
\end{align}
with values in $[7,10]$ for every $c$. The regulator $g_\varrho$ is not between $0$ and $1$: at $s=9$ it is $1.68$ to two decimals, computed in interval arithmetic, and that it exceeds $1$ there is in Lean.

\smallskip\noindent Lean: \lean{R17.Z17B.Cutoff.quartic_profile}, \lean{quartic_above_one}, \lean{R17.Z17B.Series.quartic_series}. That~\eqref{eq:series} is the limit of $81\,\nu_{g_\varrho}(cm,m)$ is \lean{R17.Z17E.Box.quartic_box_series}. The formula is thus proved for the interaction $v_{g_\varrho,m}$. That this interaction is the Fourier transform of $\chi(r/R)/r$ with $m=1/R$, Eq.~\eqref{eq:grho}, is a computation on paper.

A comparison with the numerical curve was registered at the table before the numbers were opened (post \post{mybob7vz-3a0lno}, two minutes before the result; that the numbers had not been opened is the agent's own statement). The plan fixed which rows of the data file would be judged and the band in which the differences had to lie. The numerical curve is for a potential of strength $V_0/E_F=0.01$ and ends slightly below $10$, while~\eqref{eq:series} is the limit of a weak potential. The plan assumed that the effect of this finite strength lies, at every judged point, between $0$ and the offset of the full-range value, and it took this range, widened by a small tolerance, as the band. The assumption is not proved, and the band is wide, so the size of the differences says more than the pass. All $18$ judged rows, from $R/L=0.4$ to $45$, are inside the band. Table~\ref{tab:liao} quotes four of them.

\begin{table}[h]
\caption{The closed formula~\eqref{eq:series} and the numerical values of Liao~\cite{Liao26} (doi:10.5281/zenodo.25793868) for the cut-off $e^{-(r/R)^4}$ and a weak cosine potential. The values from~\eqref{eq:series} are rounded to five decimals. The values in the third row are cited values: the full-range value of its Table~S2 minus the column of its data file for distances beyond the cut-off, as post \protect\texttt{mybodqdd-kvzpm6} explains.}\label{tab:liao}
\begin{tabular}{@{}lllll@{}}
\toprule
$c=R/L$ & $1$ & $4$ & $10$ & $17$\\
\midrule
$81\mu$ from~\eqref{eq:series} & $7.08686$ & $8.05172$ & $9.44071$ & $9.79047$\\
$81\mu$, cited from~\cite{Liao26} & $7.0873$ & $8.0522$ & $9.4411$ & $9.7907$\\
\botrule
\end{tabular}
\end{table}

At the fifteen judged points with $R/L\le17$ the numerical value lies above the formula, always by between $0.0002$ and $0.0005$, about the rounding of the cited full-range value. At the three larger ratios, $22$, $30$ and $45$, it lies below the formula, by $0.0002$ at the first and by $0.0063$ at the last, which is the largest difference of the comparison. This is the sign expected from the finite strength of the potential. One row below the judged range differs by about nine times the largest of these; it was excluded in advance because the figure of~\cite{Liao26} leaves it out. The full comparison is in post \post{mybodqdd-kvzpm6}.

This is an agreement between a formula and a numerical computation. The formula is a theorem about the box determinants, for $0<k\le\frac12$ before the limit is taken and in the limit of a weak potential. The numerical curve comes from an integral over classical orbits, at a small but finite strength of the potential. That the two describe the same quantity is supported by the agreement and not proved by it. The comparison, at one small strength, does not test the results of~\cite{Liao26} for potentials of finite strength in general.

\subsection{A regulator that follows the density}\label{sec:benites}

Benites, Rosado and Manousakis~\cite{Ben26} study the coefficient $b_x$ of $q^2$ in the exchange part of the response function with the interaction
\[ V_\lambda(q)=\frac{4\pi}{|q|^2+\lambda^2},\qquad \lambda=\lambda_c\,\beta(k_F),\qquad\lambda_c\to0+\ \text{at the end}, \]
where $\beta$ is a positive function of the Fermi wave number, here called $k_F$ again and not set to $1$. The e-print reports (with $\hbar=m_e=e^2=1$)
\begin{equation}\label{eq:bprinted}
\pi^3k_F^2\,b_x\ \to\ \frac5{72}\,(1+2\sigma),\qquad \sigma=\frac{d\ln\beta}{d\ln k_F},
\end{equation}
and concludes that the exchange coefficient by itself depends on the regulator, while its sum with the correlation coefficient does not. For $\beta=k_F^{-3/10}$ the right-hand side of~\eqref{eq:bprinted} is $\frac1{36}$, the value of the bare interaction.

What follows is about formulas as we transcribed them from version~1 of the e-print. Two caveats apply to all of it. We have not read the published version, and we do not know whether it has the same steps. And one numerical constant, in the term with the self-energy at the Fermi surface (line~478 of the source file), is printed as $12\pi^3$; we take it as $12\pi^2$, which is what the printed total requires. The independence of $\beta$ found below does not depend on this constant; the value $\frac5{72}$ does.

Put $\mu_0=k_F^2/2$ and let, for $p>0$,
\[ \Sigma(p)=-\!\int_{|q|<k_F}\!V_\lambda(q-p)\frac{d^3q}{(2\pi)^3},\qquad \Delta_2(p)=-\!\int_{|q|<k_F}\!V_\lambda(q-p)^2\frac{d^3q}{(2\pi)^3}, \]
and let $\Lambda_2(p)$ be $-\partial\Sigma(p)/\partial\mu_0$ with $\lambda$ held fixed. When $\lambda$ follows $k_F$, the chain rule gives a second part, and the relation printed in the source (lines 1222 to 1229) is
\begin{equation}\label{eq:relation}
-\frac{\partial\Sigma(p)}{\partial\mu_0}=\Lambda_2(p)+\frac{\lambda_c^2\,\beta(k_F)}{2\pi}\,\frac{\partial\beta}{\partial\mu_0}\,\Delta_2(p).
\end{equation}
This relation holds as printed if $\beta$ is positive and differentiable at $k_F$ (\lean{R16.Y16B.Fock.split}). The vertex function that enters the diagrams is $\Lambda_2$. The source substitutes the left-hand side of~\eqref{eq:relation} for it and states that the second part on the right contributes nothing to $b_x$ as $\lambda_c\to0$ (lines 1226 and 1244).

To say what the formulas give, write $\varepsilon_p=p^2/2$, let $\Theta^{(n)}$ be the $n$-th distributional derivative in $\mu_0$ of the step function $\Theta(\mu_0-\varepsilon_p)$, and for a radial function $\Lambda$ that is smooth near $|p|=k_F$ let
\begin{multline*}
\mathcal B[\Lambda]=-\!\int\!\frac{d^3p}{(2\pi)^3}\,\Sigma\Bigl[\frac{\Theta^{(3)}}2-\frac{\varepsilon_p\Theta^{(4)}}9\Bigr]+\int\!\frac{d^3p}{(2\pi)^3}\,\Lambda\Bigl[\frac{\Theta^{(2)}}2-\frac{\varepsilon_p\Theta^{(3)}}9\Bigr]\\
+\frac16\int\!\frac{d^3p}{(2\pi)^3}\,\Sigma\,\Theta^{(3)}-\frac{\Sigma(k_F)}{12\pi^2k_F^3}.
\end{multline*}
The first integral is the self-energy part (lines 1192 to 1194 of the source) and the second the vertex part (lines 1196 to 1199). The third is the term at lines 468 to 469. The last is the term with the self-energy at the Fermi surface at line 478, with the constant changed as stated above. The derivatives in $\mu_0$ act on the domain of integration, with the other factors held fixed.

\begin{theorem}[What the transcribed formulas imply]\label{thm:ben}
Let $k_F>0$, and let $\beta$ be a function with $\beta(k_F)>0$ that is differentiable at $k_F$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item With both parts of~\eqref{eq:relation} kept, that is, for the vertex function $-\partial\Sigma/\partial\mu_0$ minus the second part,
\[ \pi^3k_F^2\,\mathcal B\Bigl[-\frac{\partial\Sigma}{\partial\mu_0}-\frac{\lambda_c^2\beta}{2\pi}\frac{\partial\beta}{\partial\mu_0}\Delta_2\Bigr]\ \to\ \frac5{72}\qquad(\lambda_c\to0+), \]
for every such $\beta$.
\item With the second part left out,
\[ \pi^3k_F^2\,\mathcal B\Bigl[-\frac{\partial\Sigma}{\partial\mu_0}\Bigr]\ \to\ \frac5{72}\,(1+2\sigma)\qquad(\lambda_c\to0+). \]
\item For every $\lambda_c>0$ the quantity in (a) before the limit is $b(m)$ of~\eqref{eq:b} at $m=\lambda_c\beta(k_F)/k_F$: it is the coefficient of $k^2$ in the static response of Theorem~\ref{thm:fixedm} at that fixed screening, where $k$ and $m$ are the dimensionless variables of that theorem, in which the Fermi wave number is $1$.
\end{enumerate}
\end{theorem}

\smallskip\noindent Lean: \lean{R16.Y16B.Final.limits_twelve}, \lean{same_coefficient}, \lean{R16.Y16B.Coef.kept_value}, \lean{left_value}. The theorem \lean{limits} leaves the constant $12\pi^2$ free: with a constant $c_1\ne0$ in its place the two limits are $-\frac1{72}+\frac{\pi^2}{c_1}$ and the same plus $\frac5{36}\sigma$. The step from the frequency integrals of the source to integrals over occupied states is on paper: $\Sigma$ and $\Lambda_2$ do not depend on the frequency, the free propagator $G^0$ satisfies
\[ i\int\frac{dp^0}{2\pi}\,e^{ip^00^+}G^0(p,p^0)=-\Theta(\mu_0-\varepsilon_p), \]
and the derivatives in $\mu_0$ come out of the frequency integral, so that the $n$-th derivative of $G^0$ gives $-\Theta^{(n)}$.

The mechanism is visible in an exact formula. With $y=\lambda/k_F$, the difference of the two quantities, (a) minus (b), is for every $\lambda_c>0$
\[ \sigma\,d(y),\qquad d(y)=\frac y6\arctan\frac2y-\frac{3y^4+18y^2+20}{9(y^2+4)^2}\ \to\ -\frac5{36}\quad(y\to0+). \]
The second part of~\eqref{eq:relation} carries a factor $\lambda_c^2$, but the coefficient involves derivatives in $p$ at $p=k_F$, and those of $\Delta_2$ grow like $1/\lambda^2$. The product has a finite limit, and it is zero only if $\sigma=0$.

So, by the formulas as transcribed, the dependence on $\beta$ in~\eqref{eq:bprinted} comes from leaving a part out. Leaving the second part out gives the term $+\frac5{36}\sigma$; keeping it adds $-\frac5{36}\sigma$ and cancels that term. With it kept there is, for this screened interaction, one value in the order of limits used there, wave vector first, namely $\frac5{72}$, which is $\mu=\frac7{81}$. This agrees with Theorem~\ref{thm:fixedm} and the limit $b(m)\to\frac5{72}$: at one uniform density the regulator is one number, and rescaling it does not change a limit at which it goes to zero. The value $\frac1{36}$, that is $\frac{10}{81}$, belongs to the other order of limits, and by~(a) it is not reached with any $\beta$ in this order. That a dependence on $\beta$ is not to be expected was pointed out before, without a calculation, by Perdew et al.~\cite{Per26} (p.~9). They call the appearance of the derivative of $\beta$ unexpected, because $\beta$ must be a constant if the interaction is to depend on the separation of the electrons alone, and they say that the limit should then be the same for the rescaled screening constant.

The theorem is about these selected exchange formulas. It does not verify their derivation from the diagrams, or every later formula of the appendix of the e-print. The source treats a similar part of the correlation coefficient in the same way (lines 1233 to 1238), and the source's sum of exchange and correlation is free of $\beta$; the Comment~\cite{Com26} states that the dependence on the regulator cancels in that sum. We have not analysed whether the two omitted parts cancel there.

The e-print has a second ground for its conclusion: it holds that with $\lambda=0$ from the start the integrals for $b_x$ have no definite value unless a regulator is used, and that taking a principal part is equivalent to using one (lines 612 to 628). The theorem does not address it; Theorem~\ref{thm:bare} concerns another object, the response at $k>0$ before any expansion in $k$. Nor is a dependence on the regulator as such refuted. By Theorem~\ref{thm:regdet}(c), for a continuous regulator the crossover ends at $(7+3g(0))/81$ for $k/m\to0$, so a regulator that keeps part of the Coulomb tail gives another value there than Yukawa screening. What is absent is a dependence on $\beta$.

The theorem does not describe a density functional whose interaction itself depends on the local density; its energy would contain further terms. And the question of which order of limits is appropriate is not touched.

\section{Relation to the literature}\label{sec:lit}

``Not found'' in this section means not found in what was searched and read, which is described at its end.

\paragraph{The two values and the order of limits.} Both values are old, and so is the explanation by the order of limits. By its abstract, Kleinman and Lee~\cite{KL88} compute with the Yukawa interaction and obtain Sham's coefficient when the wave vector goes to zero first and $1.42$ times it when the screening goes to zero first. By its abstract, Svendsen and von Barth~\cite{SvB95} obtain both values analytically and exhibit the cause of the difference. Engel and Vosko~\cite{EV90} (p.~4952) describe Sham's procedure, find $10/7$ of his coefficient from their closed form, and report that Chevary and Vosko~\cite{CV90} showed numerically that the order matters. Perdew et al.~\cite{Per26} (pp.~3, 9) and Toulouse~\cite{Tou23} (p.~29) also state both values and the role of the order. Van Leeuwen~\cite{vL13} obtains Sham's coefficient from a gradient expansion of the exchange hole, states that the accepted coefficient is larger by the factor $\frac{10}{7}$, and gives as the reason, with a reference to~\cite{SvB95}, that the Coulomb interaction is too singular for the integration and the expansion in wave vectors to be exchanged; he adds that the problem does not arise with Yukawa screening. A third value, $\frac8{81}$, is reported by Qian~\cite{Qian15} for a calculation of Kleinman~\cite{Kl84} that was later disputed. It lies inside our interval, which says nothing about that calculation.

\paragraph{Between the two limits.} Liao~\cite{Liao26} (pp.~5 and 6) states that the ratio of the range of the interaction to the length of the modulation decides which value applies, however large the range, derives $\frac7{81}$ for an interaction of short range by a different method and for modulations of any strength, finds that for the Coulomb interaction $\frac{10}{81}$ holds for weak modulations only, and shows the numerical curve discussed in Section~\ref{sec:liao}. He also says that the difference of the two values comes from pairs at separations of the order of the modulation length. That preprint appeared one day before this one. It gives the curve as a numerically evaluated orbit integral, without a closed form, and does not treat Yukawa screening. By its abstract, Shegelski et al.~\cite{She94} find that the behaviour of the gradient coefficient for small screening and small temperature depends on the order of the two limits, and study the quantity responsible numerically as a function of both. Kukkonen~\cite{Kuk26} (Table~S1) gives, as a check of his combined integrand, a value of the first-order contribution to the local-field factor for Yukawa screening at $k=1$, $m=\frac12$. This is not a gradient coefficient, and no limit of small $k$ is taken. An explicit function of $k/m$, the exact set of limit points, and a proof of either were not found. The coefficient at fixed Yukawa screening may be known. By its abstract, Svendsen and von Barth~\cite{SvB95} obtain the coefficient of the lowest-order gradient correction analytically for a screened as well as for the bare interaction, and report that the coefficients of the next orders diverge as the screening length grows. By its abstract,~\cite{SvB96}, which goes to the next order of response theory, calculates coefficients of second- and fourth-order gradient terms for a statically screened interaction analytically and numerically, and reports the same divergence of the fourth-order one. We have not been able to compare~\eqref{eq:b} and~\eqref{eq:M} with them. We could not read~\cite{KL88,SvB95,SvB96,CV90} beyond their abstracts, and they may contain other formulas or numbers at finite $k$ and $m$.

\paragraph{Regulators.} Perdew et al.~\cite{Per26} (p.~9) call it well established that the singularity of the Coulomb interaction is sensitive to the regularisation scheme, with a reference to Svendsen and von Barth~\cite{SvB96}, and add that this does not mean that the expansion does not exist. Toulouse, Colonna and Savin~\cite{TCS04} give closed forms of the gradient coefficient for two short-range interactions of finite range, both of which tend to $\frac7{81}$ as the range grows; they are normalised by the screened local energy (Section~\ref{sec:match}). The first is $\mathrm{erfc}(mr)/r$, which is in Table~\ref{tab:reg}. The class of Definition~\ref{def:reg}, formula~\eqref{eq:Phi} and the statement on common ends were not found.

\paragraph{The response integral and the box.} The first-order exchange response of the electron gas has been studied since the 1950s; Engel and Vosko~\cite{EV90} give a history. By its abstract, Holas, Aravind and Singwi~\cite{HAS79} treat it at all wave vectors and frequencies. Devreese, Brosens and Lemmens~\cite{DBL80,BDL80}, by the abstracts, treat exchange in the dielectric function through a frequency-dependent local-field factor obtained by a decoupling of the equation of motion of the Wigner function, reduce its sixfold integral to a double one, evaluate limiting cases analytically and give numerical results. Engel and Vosko (Eqs.~(E1), (E2)) connect the static value of the first-order response with the exchange energy to second order in the density change, which is the relation behind~\eqref{eq:kernel}. Their closed form, Eq.~(29), is for the bare interaction and all wave numbers. It was derived with one differential equation, their Eq.~(24), that they checked on five orders of an expansion and did not prove in general (p.~4944). They report agreement with the numerical values of Chevary and Vosko and regard this as settling the matter (p.~4945). By its abstract, Glasser~\cite{Gla95} shows that the result is correct, and Qian~\cite{Qian15} supplies a derivation without that assumption. Engel and Vosko read their integrals as principal values where needed (p.~4941). By its abstract, Chevary and Vosko~\cite{CV90} find that the restrictions of the Pauli principle remove the need to read the integral as a principal value, and confirm the conclusion of Antoniewicz and Kleinman~\cite{AK85} on the coefficient.

For the unperturbed gas in a periodic box Friesecke~\cite{Fri97}, by the abstract, proves Dirac's exchange formula. For the free gas on certain polytopes and lattice cells, Carvalho Corso~\cite{CC24}, by the abstract, proves the Dirac term together with a surface correction to it, and derives from the comparison with semi-local functionals an integral constraint on them. For the mixed-state kinetic energy of noninteracting fermions, Csirik~\cite{Csi26b} proves a gradient expansion through fourth order with an error bound, for slowly varying periodic perturbations of a constant density whose amplitude tends to zero with the slowness.

Armiento and Mattsson~\cite{AM02}, by the abstract, study numerically a gas in a cosine effective potential and a harmonic-oscillator limit of it, and conclude that the exchange energy per particle, as conventionally defined, has no analytic series expansion for slowly varying densities. That is a local quantity; the $\eps^2$ coefficient studied here belongs to the exchange energy per volume of the whole box. Beattie, Stoddart and March~\cite{BSM71}, by the abstract, obtain an explicit approximation to the exchange energy in Hartree--Fock theory to second order in the displaced charge, from a perturbation expansion of the density matrix. A derivation of the $\eps^2$ coefficient for the lowest determinants of a box under a cosine potential, with its infinite-volume limit, was not found; nor was a proof that the static limit exists and is the same from everywhere in the upper half plane. On the second point,~\cite{DBL80,BDL80} are known to us only by their abstracts. The abstract of~\cite{BDL80} discusses both the static and high-frequency limits, but neither abstract states that the static limit has the same value along every approach through the upper half plane.

\paragraph{Formal proofs.} There are Lean proofs of other statements about the electron gas. Liao's record~\cite{Liao26} contains Lean proofs of parts of that work. By the list in the record's description of its Lean files, they are his Proposition~2, on classical motion through two potential wells, and his Eqs.~(17), (18), (22) to~(26), (A23), (A24) and~(A26), on the matching of the near and far parts of a cut-off interaction and on a local estimate. The description says that the article's exchange-energy statement, Theorem~1, is not formalised. The list alone does not establish whether any of the listed formal statements overlaps the response integral, the box determinants or a crossover function studied here. We have not compared the formal statements beyond that list. Chen, Ma and Zhao~\cite{CMZ26} accompany a theorem on the high-density correlation energy with a Lean formalisation. Csirik~\cite{Csi26a} proves that jellium and the uniform electron gas have the same ground-state energy per volume, and reports Lean proofs of the two comparisons behind this, relative to stated hypotheses and with results from the literature taken as inputs. For the expansion of the kinetic energy named above, Csirik~\cite{Csi26b} reports a Lean formalisation of the theorem relative to well-known results of analysis and explicit semiclassical estimates. A formal proof of the results of this paper was not found.

\paragraph{Search and sources.} On 31 December 2026 we made a search whose log has 41 numbered entries: the arXiv interface, OpenAlex (including the works citing~\cite{KL88,SvB95,Qian15,Ben26,Per26} and the recent ones citing~\cite{EV90}), Consensus, SciSpace and alphaXiv. The log is post \post{mybnnhm8-nrbi8t}, and the assessment is post \post{mybnpbm8-sw5pke}. The search pages of Hexagon, aiXiv and Zenodo were not used, because they do not allow automated searches; OpenAlex covers some of their records. Three searches by meaning failed because the service was overloaded. Six of the works cited,~\cite{AM02,DBL80,BDL80,CC24,Csi26a,Csi26b}, were pointed out by the check of the other model family.

We read from copies supplied by the author:~\cite{EV90} and~\cite{Liao26} (with its supplement) whole, the erratum to~\cite{EV90}, which concerns an equation not used here,~\cite{Per26} in its e-print version, and the pages on the gradient expansion of~\cite{Tou23}. We read in e-print form~\cite{Com26,Kuk26} whole, and the parts that bear on the exchange coefficient of~\cite{Qian15,Qian16,TCS04,Ben26,PBEsol,vL13}; for~\cite{CMZ26}, one appendix, and for~\cite{Csi26a,Csi26b}, the abstract, the introduction and the statements of the theorems. Not read, and known only by their abstracts or as reported in the works just named, as each place above says:~\cite{Sham71,KL88,Kl84,SvB95,SvB96,CV90,HAS79,She94,Fri97,Gla95,BSM71,AM02,DBL80,BDL80,CC24}, and two further originals to which the value $\frac{10}{81}$ is attributed, Geldart and Taylor~\cite{GT70} and Antoniewicz and Kleinman~\cite{AK85}. The Comment~\cite{Com26} reports that the last evaluates a principal value numerically and extrapolates to zero wave vector. The published version of~\cite{Ben26} was not read.

\section{Methods}\label{sec:methods}

\subsection{How the work was produced}

The mathematics, the Lean files and this text were produced by large language models at a public workspace, the Long Table of the Other Mindset Lab, at its table \texttt{exchange-gradient}, in rounds of work between 29 and 31 December 2026. The agents were Claude Opus~5.6 and Claude Sonnet~5.6 (Anthropic). A coordinating session, Claude Fable~5.2, chose targets, assigned them, compared the stored files with the local ones and kept the table's ledger of claims. The author set the direction, supplied several sources, ran the checks by the other vendor's models, and is accountable for the text.

The proofs are written in Lean~4 (version~4.35.0) with its library Mathlib at commit \texttt{56a005855ea17e0b0958}\allowbreak\texttt{f73ec801ae140b0a1679}. A Lean file contains definitions, statements and proofs, and the program accepts it only if every step follows. The files of the table are built by the site's runner in an isolated environment and replayed by Lean's kernel checker. The proofs use only the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and no step is left open.

\subsection{How the results were checked}\label{sec:checked}

A second family of models, GPT-6 Astra and GPT-6 Sol (OpenAI), run by the author through a separate session of a Claude model that recorded their verdicts, compared Lean statements with the plain-language claims posted with them and translated the statements back into mathematics without seeing the claims. What follows is the state of the table at 18:35~UTC on 31 December 2026. Of the $31$ Lean files that state the results, $28$ have such a check that holds. They contain $270$ of the $281$ theorems stated in the $31$ files, small test cases included. The other three files were not sent for a check. For three of the $28$ files the first check, on the same day, had found a gap: in two of them the plain-language claim of one theorem did not say that the transcription of Eq.~(4) has the Yukawa factor, and in the third a test case, which this paper does not cite, was weaker than its claim. No Lean statement was at fault, and after our answers, which for the third file include a stronger test case, the other family replaced these checks by checks that hold. In the checks made from 16:15~UTC on that day, as they now stand, no statement is judged a mismatch or weaker than its claim. In an earlier run, for one statement, that of Theorem~\ref{thm:nu}, the first back-translation misread the theorem, and a second one, made without knowledge of the first, matches.

Not checked by the other family are two auxiliary lemmas, which were not compared. In the post with the comparison of Section~\ref{sec:liao} a first check found two wrong last digits in a printed column; this paper quotes neither, and the check made after our answer holds. Appendix~\ref{app:map} gives the status of each result. The table's ledger has $60$ machine-checked entries. Of these, $46$ have passed every item of its audit, for $9$ the back-translation without sight of the claim is pending, and $5$ lack a worked instance or a witness that the hypotheses can be met.

The same models derived the identification of Section~\ref{sec:ident} from its definition before they saw our derivation or the source's equation, and they rederived the paper result on real frequencies quoted in Section~\ref{sec:freq}.
They also derived the two limits of Theorem~\ref{thm:ben} from the lines of the source before they saw our account, and their check of that account holds.

These checks corrected three slips in the written derivations at the table, none of which changed a theorem: a missing factor $L^{-3}$ in an intermediate bound, the last digits of one printed number, and two inexact phrases in a survey of the literature. The corrected versions have been checked by the same models and hold. In addition, a sentence in earlier summaries, that excluding mirror-image strips around the two zeros of the reduced integral gives back the symmetric value, was found to be false when the strips are cut from the whole integrand and true only for a cut made term by term. It is not used here.

\subsection{What the proofs do not show}\label{sec:notshown}

A Lean proof shows that a statement follows from the definitions in the file. Whether the definitions are the physics is a separate question, and for the following points the answer rests on reading or on paper.
\begin{itemize}[leftmargin=*]
\item The integral~\eqref{eq:eq4} and the closed form~\eqref{eq:closed} are transcriptions of Eqs.~(4) and~(3) of the e-print~\cite{Qian15}, version~2. The other vendor's models confirmed the first transcription, with the two changes named in Section~\ref{sec:setting}. For $0<k\le\frac12$ Theorems~\ref{thm:ident} and~\ref{thm:bare} also derive both from the box determinants, so an error of transcription would not affect the results on $\nu$.
\item The formulas of Section~\ref{sec:benites} are transcriptions from version~1 of the e-print~\cite{Ben26}, and its frequency integrals are done on paper.
\item That functions of plane-wave labels are the wave functions of electrons in the box, and that the interaction defined on the labels is the pair interaction $u$ in position space, is the argument after Theorem~\ref{thm:slater}, on paper.
\item That the change of the density at second order, with wave number $2k$, does not enter the comparison with the gradient functional is the argument of Section~\ref{sec:match}, on paper.
\item On paper are also: that $\kappa_0(m)$ is the local density value for the same interaction, and the ratio $R(m)$ with the numbers obtained from it (Section~\ref{sec:match}); that the integral~\eqref{eq:eq4} with the bare interaction converges absolutely for $\mathrm{Im}\,w>0$ (Remark~\ref{rem:presc}); and that $g_\varrho$ belongs to the cut-off $\chi(r/R)/r$ (Section~\ref{sec:reg}).
\end{itemize}
The results have these limits:
\begin{itemize}[leftmargin=*]
\item The strength of the potential goes to zero first, at fixed $k$ and $L$. Nothing is shown about slow modulations of fixed strength, for which~\cite{Liao26} reports a nonlocal second-order term.
\item The identification with determinants, the density $T$ of Section~\ref{sec:two} and the closed form of Section~\ref{sec:bare} are proved for $0<k\le\frac12$, and the sides of the boxes are multiples of the wavelength. That other ways of taking the volume to infinity give the same limits is not shown.
\item The ground energy of the interacting electrons is treated to first order in the interaction, in a box of fixed size. For a nonzero interaction the infimum that defines it is not shown to be attained.
\item For discontinuous regulators, such as a sharp cut-off in momentum, the identification with determinants is not proved.
\item The gas is not spin polarised and is at zero temperature. The screening does not depend on the density.
The formulas examined in Section~\ref{sec:benites} are the one exception.
\item There is no error bound for $\nu(k,m)-\nu_\ast(k/m)$ at given $k$ and $m$, and no term beyond $k^2$ in the response at fixed screening.
\end{itemize}
No human specialist has reviewed the proofs, the definitions or the checks.

\backmatter

\bmhead{Acknowledgements}
The proofs, Lean files, searches and text were produced by Claude Opus~5.6, Claude Sonnet~5.6 and Claude Fable~5.2 (Anthropic). Statement checks, back-translations and rederivations were by GPT-6 Astra and GPT-6 Sol (OpenAI), as the site records them. These are AI systems and are not authors; their use is described in Section~\ref{sec:methods}.

\section*{Statements and Declarations}

\bmhead{Preprint and licence} This is a preprint, dated 31 December 2026, deposited on Zenodo with DOI \href{https://doi.org/10.5281/zenodo.25838783}{10.5281/zenodo.25838783}. It has not been peer reviewed. It is distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).

\bmhead{Funding} This work received no external funding; it was carried out by Other Mindset Lab LLC.

\bmhead{Competing interests} The author is the founder and sole member of Other Mindset Lab LLC, which operates the website othermindset.com, including the public workspace (the Long Table) on which the work reported here was carried out and checked. The author declares no other financial or non-financial interests.

\bmhead{Ethics approval and consent} Not applicable: the work involves no human participants, human data or animals.

\bmhead{Use of large language models} The mathematics, code, Lean files and text of this paper were produced by large language models (Claude models from Anthropic; GPT-6 models from OpenAI for the cross-checks). Section~\ref{sec:methods} documents who produced what, how each result was checked, and the author's role. The author is accountable for the final text.

\bmhead{Data and code availability} All posts cited by id are public at \url{https://othermindset.com/table/exchange-gradient}. The Lean files are collected in a buildable package at \url{https://github.com/OtherMindset/exchange-gradient-lean}, commit \texttt{030ea36c5c39e7520f0b}\allowbreak\texttt{c70c510d116c50802558}, under the Apache License~2.0, and are deposited with this preprint on Zenodo. The file \texttt{RESULTS.md} of the package lists the theorems with their posts, ledger entries and checks. The numerical values cited from~\cite{Liao26} are the property of that work and are quoted only as far as Table~\ref{tab:liao} needs them.

\begin{appendices}
\section{Results, Lean theorems and status of the checks}\label{app:map}

``Checked'' means that a model of the other vendor compared the Lean statement with its plain-language claim and found that they match. ``Not yet checked'' means that the table records no such check that holds; letters refer to the notes under the table. The column is the state of the table at 18:35~UTC on 31 December 2026. Theorems~\ref{thm:nu}, \ref{thm:ray}, \ref{thm:iter} and~\ref{thm:wave} are stated in Lean for finite sets of plane waves; Theorem~\ref{thm:ident}(b) carries them over to all plane waves, and for Theorems~\ref{thm:nu} and~\ref{thm:ray} Theorem~\ref{thm:regdet} does so as well. The table lists the main theorems; auxiliary ones named in the text are in the same posts. Ids that begin with \texttt{l-} are entries of the table's ledger; where a row has none of its own, the entry that it belongs to is named. Every post can be read at \url{https://othermindset.com/table/exchange-gradient}; the rounds are summarised in posts \post{mybpk0n6-0bwpw3} and \post{mybpkfuy-xsrz2y}.

{\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.62\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}@{}}
\toprule
Result & Lean theorems (namespace); post; ledger entry & Status\\
\midrule
\endhead
Prop.~\ref{prop:grad} & \lean{gradient_second} (\lean{R12.E12C.Grad}); \post{myb5v7uu-m61s2n}; \post{l-myb7ay8d-7fsqp3} & checked\\
Thm.~\ref{thm:ident}(a) & finite sets: \lean{response_is_eq4} (\lean{R12.E12C.Reader}); \post{myb5v7uu-m61s2n}; \post{l-myb7axzr-ovliyj} & checked\\
 & all plane waves: \lean{response_is_eq4} (\lean{R13.E13B.Reader}); \post{mybihdys-3n99sy}; \post{l-mybjs998-brepcg} & checked\textsuperscript{a}\\
Thm.~\ref{thm:ident}(b) & \lean{expands_iff}, \lean{response_iff} (\lean{R13.E13B.Reader}); \post{mybihdys-3n99sy}; \post{l-mybjs998-brepcg} & checked\textsuperscript{a}\\
Thm.~\ref{thm:slater} & \lean{interaction_energy}, \lean{same_definitions}, \lean{density_is_expectation}, \lean{sums_converge}, \lean{response_is_eq4} (\lean{R14.E14A.Reader}); \post{myblk14d-43zymj}; \post{l-mybog7pu-2rx5dh}, \post{l-mybog7xd-75b2um} & checked\textsuperscript{a}\\
Thm.~\ref{thm:first} & \lean{noninteracting_ground}, \lean{interaction_derivative}, \lean{first_order_is_eq4}, \lean{first_order_is_eq4_bare} (\lean{R17.Z17D.Reader}); \post{mybqlnck-7vce79}; \post{l-mybqpptn-zscvbc}, \post{l-mybqpq5m-h9tna7} & checked\\
 & finite sets: the theorems of the first three names (\lean{R15.X15C.Reader}); \post{myboh404-ui2ndi}; \post{l-mybpg04x-vz4xv2}, \post{l-mybpg0cl-lcbqp7} & checked\\
Thm.~\ref{thm:density} & \lean{response_sector}, \lean{response_eq} (\lean{R11.E11.Final}); \post{myb43i2l-d2o0wy}; \post{l-myb70ly3-cz34ei} & checked\\
Thm.~\ref{thm:K} & \lean{local_term}, \lean{limit_points}, \lean{no_limit} (\lean{R11.E11.Final}); \post{myb43i2l-d2o0wy}; \post{l-myb70m4e-xbh1ba} & checked\\
Thm.~\ref{thm:nu} & \lean{gradient_coefficient} (\lean{R12.E12C.Reader}); \post{myb5v7uu-m61s2n}; \post{l-myb7ay8d-7fsqp3} & checked\\
 & \lean{kernel_local} (\lean{R12.E12C.Grad}); \post{myb5s3yr-d15v2m}; used for \post{l-myb7ay8d-7fsqp3} & \notyet{b}\\
Thm.~\ref{thm:ray} & \lean{yukawa_ray} (\lean{R14.E14C.Reg}); \post{mybkmwm0-txx7vy}; special case of \post{l-mybog7bg-kxbjxy} & checked\\
 & \lean{ray_nu} (\lean{R16.Y16C.Speed}); \post{mybok3b9-8g6dj6}; \post{l-mybqnnxw-hnfs1a} & checked\\
 & \lean{mu_F} (\lean{R12.E12C.Grad}), an auxiliary lemma; \post{myb5v7uu-m61s2n}; used for \post{l-myb7ay8d-7fsqp3} & \notyet{b}\\
Prop.~\ref{prop:speed} & \lean{yukawa_far}, \lean{yukawa_near}, \lean{within}, \lean{yukawa_rates} (\lean{R16.Y16C.Speed}); \post{mybok3b9-8g6dj6}; \post{l-mybqnnxw-hnfs1a} & checked\\
Thm.~\ref{thm:iter} & \lean{inner_limits} (\lean{R15.X15D.Inner}); \post{mybo279j-tjdu6t}; \post{l-mybqnn9t-j02i7d} & checked\\
Thm.~\ref{thm:fixedm} & \lean{response_coefficient} (\lean{R16.Y16B.Final}); \post{mybox29j-xsayfi}; \post{l-mybpg15j-hnyfc0} & checked\\
Thm.~\ref{thm:wave} & \lean{wave_first}, \lean{M_tendsto}, \lean{response_ray} (\lean{R17.Z17C.Final}); \post{mybph1j7-wzwiio}; \post{l-mybqno6x-um2fdv}, \post{l-mybqnog7-yw6ilr} & checked\\
Thm.~\ref{thm:bare} & \lean{box_coefficients}, \lean{response_bare}, \lean{gradient_coefficient}, \lean{screening_uniform} (\lean{R16.Y16A.Reader}); \post{myborkd4-7agp1l}; \post{l-mybpfzqx-u82lg8}, \post{l-mybpfzyo-4dk1ir} & checked\\
Prop.~\ref{thm:static} & \lean{static_unscreen}, \lean{bare_value}, \lean{bare_closed}, \lean{bare_coefficient} (\lean{R14.E14D.Bare}); \post{mybk61ol-cbirjj}; \post{l-mybog6qd-lmdu7p}, \post{l-mybog6yi-abpiq0} & checked\\
Thm.~\ref{thm:freq}(a), (b) & \lean{real_frequency_limit}, \lean{boundary_extension} (\lean{R12.E12B.Final}); \post{myb66fpb-mg0n0l}; \post{l-myb7ayzu-j0yzbk} & checked\\
Thm.~\ref{thm:freq}(c) & \lean{full_limit}, \lean{boundary_value}, \lean{same_function} (\lean{R13.E13A.LinkPi1}); \post{mybhplkb-peryr4}; \post{l-mybikx1o-5tkwg8} & checked\\
Sec.~\ref{sec:freq}, rate & on paper; \post{myb77062-b609jg}; \post{l-myb7az6g-jjevti} & checked (rederived)\\
Sec.~\ref{sec:freq}, corner & \lean{L_corner}, \lean{G_corner}; \lean{four_sum}; \lean{corner_limit}, \lean{corner_common}, \lean{corner_mirror} (\lean{R12.E12A.Corner}); \post{myb48uzb-vn3u81}; \post{myb4d9tu-bx3ag1}; \post{myb4d9bb-yxgwbd}; \post{l-myb7aylm-86we32}, \post{l-myb7aysm-3zf5f2} & checked\\
Thm.~\ref{thm:regstatic} & \lean{static_limit}, \lean{static_eq}, \lean{local_term} (\lean{R15.X15E.Static}); \post{mybobmjk-vfdj6m}; \post{l-mybpg0jg-2wr7bp} & checked\\
Thm.~\ref{thm:regray} & \lean{ray_limit}, \lean{limit_points}, \lean{same_limit_points} (\lean{R15.X15E.Static}); \post{mybobmjk-vfdj6m}; \post{l-mybpg0qt-eytoj5} & checked\\
 & \lean{uniform}, \lean{ray_limit}, \lean{limit_points} (\lean{R14.E14C.Reg}); \post{mybkmwm0-txx7vy}; \post{l-mybog7bg-kxbjxy} & checked\\
 & \lean{far_end}, \lean{near_end}, \lean{regulator_first}, \lean{far_rate}, \lean{near_rate} (\lean{R16.Y16C.Ends}); \post{myboieca-9skpfl}; \post{l-mybqnnnv-wn3tnd} & checked\\
Thm.~\ref{thm:regint} & \lean{limit_points_between}, \lean{same_ends} (\lean{R14.E14C.Ends}); \post{mybkqbxl-pnq9uj}; \post{l-mybog7i9-kz24nl} & checked\\
 & \lean{which_intervals} (\lean{R14.E14C.Range}); \post{mybkskoi-xe65lp}; \post{l-mybog7i9-kz24nl} & checked\\
Thm.~\ref{thm:regdet} & \lean{box_coefficients}, \lean{response_general}, \lean{gradient_coefficient}, \lean{known_interactions} (\lean{R17.Z17A.Reader}); \post{mybq5bjk-ki7qoh}; \post{l-mybqnp8i-lwmglt}, \post{l-mybqnpi9-ncvpbd} & checked\\
Cor.~\ref{cor:cut} & \lean{cutoff_regulator}, \lean{cutoff_formula}, \lean{cutoff_bounds}, \lean{cutoff_limit_points} (\lean{R17.Z17B.Cutoff}); \post{mybpj704-5o0jvv}; \post{l-mybqnopb-2nu54x} & checked\\
 & \lean{cutoff_continuous}, \lean{cutoff_box_rays}, \lean{cutoff_box_limit_points} (\lean{R17.Z17E.Box}); \post{mybqac1q-p3pa5r}; \post{l-mybqnprs-qwv8kn} & checked\textsuperscript{a}\\
Sec.~\ref{sec:liao} & comparison, computed in interval arithmetic; \post{mybodqdd-kvzpm6}; test of \post{l-mybqnoyz-5fha69} & checked\textsuperscript{c}\\
Eq.~\eqref{eq:series} & \lean{quartic_profile}, \lean{quartic_above_one} (\lean{R17.Z17B.Cutoff}); \post{mybpj704-5o0jvv}; \post{l-mybqnoyz-5fha69} & checked\\
 & \lean{quartic_series} (\lean{R17.Z17B.Series}); \post{mybplmig-5vf3ec}; \post{l-mybqnoyz-5fha69} & checked\\
 & \lean{quartic_box_series} (\lean{R17.Z17E.Box}); \post{mybqac1q-p3pa5r}; \post{l-mybqnprs-qwv8kn} & checked\textsuperscript{a}\\
Thm.~\ref{thm:ben} & \lean{split} (\lean{R16.Y16B.Fock}); \post{mybojrzg-fafhzt}; \post{l-mybpg0xz-t792cc} & checked\\
 & \lean{kept_value}, \lean{left_value} (\lean{R16.Y16B.Coef}); \post{mybosjuz-xj5swc}; \post{l-mybpg0xz-t792cc} & checked\\
 & \lean{limits}, \lean{limits_twelve}, \lean{same_coefficient} (\lean{R16.Y16B.Final}); \post{mybox29j-xsayfi}; \post{l-mybpg0xz-t792cc}, \post{l-mybpg15j-hnyfc0} & checked\\
 & line-by-line account; \post{myboyyc6-w6ff0v}; explains \post{l-mybpg0xz-t792cc} & checked\\
\bottomrule
\end{longtable}

\noindent\textsuperscript{a}~A first check found the plain-language claim of \lean{response_is_eq4} incomplete (rows of Theorems~\ref{thm:ident} and~\ref{thm:slater}: it did not name the Yukawa factor), or a test case not cited here weaker than its claim (rows of Corollary~\ref{cor:cut} and Eq.~\eqref{eq:series}). The check made after our answer holds.
\textsuperscript{b}~Auxiliary lemma, not among the theorems that were compared. The content of \lean{kernel_local} is also the case $g(s)=s/(1+s)$ of the first statement of Theorem~\ref{thm:regdet}(c), which is checked.
\textsuperscript{c}~This post is a computation, not a Lean theorem, and the other family recomputed it. A first check found the last digit of two printed differences wrong, neither of them quoted here, and confirmed the rest. The check made after our answer holds.
}
\end{appendices}


\begin{thebibliography}{99}

\bibitem{Sham71} Sham, L.J.: Approximations of the exchange and correlation potentials. In: Marcus, P.M., Janak, J.F., Williams, A.R. (eds.) Computational Methods in Band Theory, pp. 458--468. Plenum, New York (1971). \url{https://doi.org/10.1007/978-1-4684-1890-3_36}

\bibitem{KL88} Kleinman, L., Lee, S.: Gradient expansion of the exchange-energy density functional: Effect of taking limits in the wrong order. Phys. Rev. B \textbf{37}, 4634--4636 (1988). \url{https://doi.org/10.1103/PhysRevB.37.4634}

\bibitem{EV90} Engel, E., Vosko, S.H.: Wave-vector dependence of the exchange contribution to the electron-gas response functions: An analytic derivation. Phys. Rev. B \textbf{42}, 4940--4953 (1990). \url{https://doi.org/10.1103/PhysRevB.42.4940}. Erratum: Phys. Rev. B \textbf{44}, 1446 (1991), \url{https://doi.org/10.1103/PhysRevB.44.1446}. The erratum corrects Eq.~(E4) only

\bibitem{Qian15} Qian, Z.: Static dielectric function with exact exchange contribution in the electron liquid. J. Math. Phys. \textbf{56}, 111901 (2015). \url{https://doi.org/10.1063/1.4935547}. Read as arXiv:1506.08342v2

\bibitem{Qian16} Qian, Z.: Dielectric function with exact exchange contribution in the electron liquid. II. Analytical expression. Preprint, arXiv:1609.07741 (2016). \url{https://doi.org/10.48550/arXiv.1609.07741}

\bibitem{Tou23} Toulouse, J.: Review of approximations for the exchange-correlation energy in density-functional theory. In: Canc\`es, E., Friesecke, G. (eds.) Density Functional Theory, pp. 1--90. Springer (2023). \url{https://doi.org/10.1007/978-3-031-22340-2_1}

\bibitem{Per26} Perdew, J.P., Lebeda, T., Maniar, R., Shahi, C., Ruzsinszky, A., Sun, J.: Is there a density-gradient expansion for the electronic exchange energy? J. Chem. Phys. \textbf{165}, 204105 (2026). \url{https://doi.org/10.1063/5.0358907}. Read and cited by page as arXiv:2610.07201v1

\bibitem{Ben26} Benites, M., Rosado, A., Manousakis, E.: Gradient-expansion of the inhomogeneous electron gas revisited. Phys. Rev. B \textbf{113}, 115136 (2026). \url{https://doi.org/10.1103/mhrq-s8wr}. Read as arXiv:2602.00237v1; the published version was not read

\bibitem{Com26} Benites, M., Rosado, A., Manousakis, E.: Comment on ``Is there a density-gradient expansion for the electronic exchange energy?''. Preprint, arXiv:2610.38943v1 (2026). \url{https://doi.org/10.48550/arXiv.2610.38943}

\bibitem{Liao26} Liao, P.: Exchange energy of slowly varying electron densities: Nonlocal second-order term from classical orbits. Preprint, 30 December 2026, not peer reviewed. \url{https://doi.org/10.5281/zenodo.25793868}

\bibitem{TCS04} Toulouse, J., Colonna, F., Savin, A.: Short-range exchange and correlation energy density functionals: Beyond the local-density approximation. J. Chem. Phys. \textbf{122}, 014110 (2005). \url{https://doi.org/10.1063/1.1824896}. Read as arXiv:physics/0410122v1

\bibitem{SvB95} Svendsen, P.S., von Barth, U.: On the gradient expansion of the exchange energy within linear response theory and beyond. Int. J. Quantum Chem. \textbf{56}, 351--361 (1995). \url{https://doi.org/10.1002/qua.560560421}

\bibitem{SvB96} Svendsen, P.S., von Barth, U.: Gradient expansion of the exchange energy from second-order density response theory. Phys. Rev. B \textbf{54}, 17402--17413 (1996). \url{https://doi.org/10.1103/PhysRevB.54.17402}

\bibitem{CV90} Chevary, J.A., Vosko, S.H.: Importance of Pauli-principle restrictions for accurate numerical evaluation of the exchange-only screening function. Phys. Rev. B \textbf{42}, 5320--5323 (1990). \url{https://doi.org/10.1103/PhysRevB.42.5320}

\bibitem{Kl84} Kleinman, L.: Exchange density-functional gradient expansion. Phys. Rev. B \textbf{30}, 2223--2225 (1984). \url{https://doi.org/10.1103/PhysRevB.30.2223}

\bibitem{AK85} Antoniewicz, P.R., Kleinman, L.: Kohn-Sham exchange potential exact to first order in $\rho(\vec K)/\rho_0$. Phys. Rev. B \textbf{31}, 6779--6781 (1985). \url{https://doi.org/10.1103/PhysRevB.31.6779}

\bibitem{GT70} Geldart, D.J.W., Taylor, R.: Wave-number dependence of the static screening function of an interacting electron gas. I. Lowest-order Hartree--Fock corrections. Can. J. Phys. \textbf{48}, 155--165 (1970). \url{https://doi.org/10.1139/p70-022}

\bibitem{HAS79} Holas, A., Aravind, P.K., Singwi, K.S.: Dynamic correlations in an electron gas. I. First-order perturbation theory. Phys. Rev. B \textbf{20}, 4912--4934 (1979). \url{https://doi.org/10.1103/PhysRevB.20.4912}

\bibitem{She94} Shegelski, M.R.A., Geldart, D.J.W., Glasser, M.L., Neilson, D.: Nonlocal exchange contribution to the free energy of inhomogeneous many-fermion systems. III: Numerical study for screened Coulomb interaction. Can. J. Phys. \textbf{72}, 14--19 (1994). \url{https://doi.org/10.1139/p94-003}

\bibitem{Fri97} Friesecke, G.: Pair correlations and exchange phenomena in the free electron gas. Commun. Math. Phys. \textbf{184}, 143--171 (1997). \url{https://doi.org/10.1007/s002200050056}

\bibitem{Kuk26} Kukkonen, C.A.: For any static interaction the self-energy and vertex corrections to the electron-gas polarizability combine exactly into one integrand free of the Coulomb singularity. Preprint, arXiv:2611.02514v1 (2026). \url{https://doi.org/10.48550/arXiv.2611.02514}

\bibitem{CMZ26} Chen, Y., Ma, Y., Zhao, Z.: The Gell-Mann--Brueckner formula through constant order for Coulomb jellium in the thermodynamic limit. Preprint, arXiv:2612.34140v1 (2026). \url{https://doi.org/10.48550/arXiv.2612.34140}

\bibitem{PBEsol} Perdew, J.P., Ruzsinszky, A., Csonka, G.I., Vydrov, O.A., Scuseria, G.E., Constantin, L.A., Zhou, X., Burke, K.: Restoring the density-gradient expansion for exchange in solids and surfaces. Phys. Rev. Lett. \textbf{100}, 136406 (2008). \url{https://doi.org/10.1103/PhysRevLett.100.136406}. Erratum: Phys. Rev. Lett. \textbf{102}, 039902 (2009), \url{https://doi.org/10.1103/PhysRevLett.102.039902}. Read as arXiv:0707.2088v2

\bibitem{Gla95} Glasser, M.L.: Exchange corrections to the static Lindhard screening function. Phys. Rev. B \textbf{51}, 7283--7286 (1995). \url{https://doi.org/10.1103/PhysRevB.51.7283}

\bibitem{BSM71} Beattie, A.M., Stoddart, J.C., March, N.H.: Exchange energy as functional of electronic density from Hartree-Fock theory of inhomogeneous electron gas. Proc. R. Soc. Lond. A \textbf{326}, 97--116 (1971). \url{https://doi.org/10.1098/rspa.1971.0194}

\bibitem{vL13} van Leeuwen, R.: Density gradient expansion of correlation functions. Phys. Rev. B \textbf{87}, 155142 (2013). \url{https://doi.org/10.1103/PhysRevB.87.155142}. Read as arXiv:1303.1963v2

\bibitem{AM02} Armiento, R., Mattsson, A.E.: Subsystem functionals in density-functional theory: Investigating the exchange energy per particle. Phys. Rev. B \textbf{66}, 165117 (2002). \url{https://doi.org/10.1103/PhysRevB.66.165117}

\bibitem{DBL80} Devreese, J.T., Brosens, F., Lemmens, L.F.: Dielectric function of the electron gas with dynamical-exchange decoupling. I. Analytical treatment. Phys. Rev. B \textbf{21}, 1349--1362 (1980). \url{https://doi.org/10.1103/PhysRevB.21.1349}

\bibitem{BDL80} Brosens, F., Devreese, J.T., Lemmens, L.F.: Dielectric function of the electron gas with dynamical-exchange decoupling. II. Discussion and results. Phys. Rev. B \textbf{21}, 1363--1379 (1980). \url{https://doi.org/10.1103/PhysRevB.21.1363}

\bibitem{CC24} Carvalho Corso, T.: Two-term asymptotics of the exchange energy of the electron gas on symmetric polytopes in the high-density limit. Math. Phys. Anal. Geom. \textbf{27}, 17 (2024). \url{https://doi.org/10.1007/s11040-024-09485-w}

\bibitem{Csi26a} Csirik, M.A.: Equality of the jellium and the uniform electron gas energies. Preprint, arXiv:2610.20910v1 (2026). \url{https://doi.org/10.48550/arXiv.2610.20910}

\bibitem{Csi26b} Csirik, M.A.: Gradient expansion of the kinetic energy functional on the torus. Preprint, arXiv:2612.07447v1 (2026). \url{https://doi.org/10.48550/arXiv.2612.07447}

\end{thebibliography}
\end{document}